\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{exblue}{HTML}{006BA4}
\definecolor{exbluefill}{HTML}{DCEBF5}
\definecolor{explum}{HTML}{5B3A82}
\definecolor{explumfill}{HTML}{EEE7F5}
\definecolor{exverm}{HTML}{D55E00}
\definecolor{exvermfill}{HTML}{FBECE2}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Finite-Temperature Excitonic Order and Counterflow\\[0.14em]
  Stiffness in Repulsive Spinless Fermion Bilayers}
\newcommand{\pdfpapertitle}{Finite-Temperature Excitonic Order and Counterflow Stiffness in Repulsive Spinless Fermion Bilayers}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 29, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Finite-temperature three-dimensional excitonic condensation, two-dimensional algebraic excitonic order, positive counterflow stiffness, and rational-filling insulating contrast in repulsive spinless fermion bilayers},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.32\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.18\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\renewcommand{\arraystretch}{1.15}
\newtheoremstyle{exthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{exrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{exthm}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{exrem}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.24\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{4.0mm}%
    \setlength{\rightmargin}{4.0mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.01}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.18\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\half}{\tfrac{1}{2}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.6pt}{16.6pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Electron--hole pairing from purely repulsive interactions has long been predicted to produce finite-temperature excitonic condensation in three-dimensional systems, and Berezinskii--Kosterlitz--Thouless algebraic order and counterflow superfluidity in two-dimensional bilayers. For two layers of spinless fermions on a lattice of \(V\) sites per layer with equal-and-opposite intralayer hoppings and uniform on-site interlayer repulsion \(U > 0\), a second-layer particle--hole transformation maps the fixed canonical electron-number sector \((m, V - m)\) unitarily onto the spin-balanced attractive spin-\(1/2\) Hubbard sector \((m, m)\), at filling \(m/V\) per spin species, up to the additive constant \(U m\). Yet proving positive-temperature pairing order and positive superfluid stiffness away from half filling in fixed canonical sectors has remained a central challenge for microscopic lattice fermions without interlayer tunneling, pair-hopping terms, or external baths. Here we establish both finite-temperature excitonic order and positive counterflow stiffness directly from this lattice Hamiltonian on the two-dimensional square and three-dimensional simple cubic tori, with all nearest-neighbor bonds present and all four on-site states retained. Given any filling window bounded away from empty, full, and half filling, any finite inverse-temperature ratio \(B > 1\), and any non-half rational filling \(p/q \in (0, 1)\), we fix in each dimension \(d \in \{2, 3\}\) a periodic unit cell and a base scale \(b \ge 1\). For sufficiently small \(U > 0\) and then sufficiently small \(v > 0\) depending on \(U\), a dispersive periodic modulation with just two positive hopping magnitudes \(\{2, v\}\) yields positive counterflow stiffness throughout \(b \le \beta v^2 / U \le B b\) and the prescribed filling window on all sufficiently large tori with equal even cell repetitions \(l\) per axis, together with uniform excitonic off-diagonal long-range order across all distinct sites (and a macroscopic correlation-matrix eigenvalue) in three dimensions, and algebraic upper and lower correlation bounds in two dimensions (with generally distinct positive exponents, a distinct-cell lower bound of exponent \(10^{-8}\) in cell distance for at least one site pair per cell pair, and a largest eigenvalue at least a positive constant times \(V / (1 + 2l)^{10^{-8}}\) while remaining subextensive at every fixed positive temperature). Strikingly, at exact filling \(m/V = p/q\) on all sufficiently large tori of \(2ql\) ordered cells per axis, keeping the same repulsion \(U\) and hopping set \(\{2, v\}\) while merely reassigning which nearest-neighbor bonds carry amplitude \(2\) produces a dispersive dimerized insulator. At these couplings, its exciton correlations decay exponentially at all temperatures, its zero-twist in-phase and counterflow stiffnesses decay exponentially with linear size uniformly over bounded twist directions and all positive temperatures (more generally at bounded aspect ratio), and on every commensurate torus of at least three insulating cells per axis it has a unique uniformly gapped canonical ground state, plus a volume-independent single-particle charge gap once \(v \le U / 10^{15}\). Thus neither the coupling strengths nor the absence of flat bands fixes the finite-temperature phase; in our constructions, arranging the strong bonds into sublattice-imbalanced trees or disjoint dimers selects between coherent excitonic order and a gapped insulator. The proof combines canonical correlation nonnegativity and twist inequalities, bipartite ground-state multiplets with uniform interior charge gaps, virtual superexchange between bipartite clusters, canonical number projection using an internal lattice reservoir, and multiscale integer-vortex bounds, and has been formally verified in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Excitonic condensation in electron--hole systems was proposed in the 1960s by Keldysh and Kopaev~\cite{keldysh1964}, J\'erome, Rice, and Kohn~\cite{jrk1967}, and Halperin and Rice~\cite{halperin1968} as an interaction-driven instability of semimetals and narrow-gap semiconductors. A decade later, Lozovik and Yudson~\cite{lozovik1975,lozovik1976} pointed out that placing electrons and holes in spatially separated parallel layers suppresses direct recombination while preserving interlayer attraction, giving rise to counterflow superfluidity in which equal and opposite electrical currents flow dissipationlessly in the two layers. For quantum Hall bilayers, Moon et al.~\cite{moon1995} related the interlayer phase stiffness to the energy of charged vortices and estimated the Kosterlitz--Thouless transition temperature as a function of layer separation.

Experimental evidence for bilayer excitonic coherence and counterflow superfluidity has been obtained in semiconductor double quantum wells in the quantum Hall regime~\cite{kellogg2004,eisenstein2004,eisenstein2014} and in double bilayer graphene~\cite{li2017,liu2017}. In transition-metal dichalcogenide double layers, interlayer tunneling and electroluminescence measurements have provided evidence for exciton condensation~\cite{wang2019}, while recent measurements in \(\mathrm{MoSe}_2/\mathrm{hBN}/\mathrm{WSe}_2\) heterostructures have demonstrated perfect Coulomb drag accompanied by finite counterflow resistance~\cite{qi2025}, underscoring the physical distinction between exciton transport and dissipationless superfluidity.

On the lattice, exact-diagonalization studies of a \(4 \times 4\) spinless electron bilayer with separately conserved layer populations and opposite-sign hoppings~\cite{kaneko2013} directly probed the uniform-hopping limit of our Hamiltonian (whose equal-mass case at layer fillings \(1/4\) and \(3/4\) coincides with our model up to a sector constant), while determinant quantum Monte Carlo calculations for a spinful Hubbard bilayer near the \(SU(4)\) point~\cite{huang2020} estimated a Berezinskii--Kosterlitz--Thouless (BKT) transition temperature from superfluid density and finite-size scaling of \emph{biexciton} correlations (whereas the order parameter studied here transfers a single electron between layers).

Despite this rich physical, experimental, and numerical history, establishing rigorously that purely repulsive microscopic lattice interactions sustain both interlayer coherence and a positive free-energy cost for a relative phase twist at fixed layer populations has remained challenging. In two dimensions, the Mermin--Wagner and Hohenberg theorems~\cite{mw1966,hohenberg1967} and the Hubbard correlation bounds of Koma and Tasaki~\cite{komatasaki1992} exclude genuine off-diagonal long-range order (ODLRO)~\cite{yang1962} at any positive temperature in the short-range setting considered here, leaving BKT algebraic order~\cite{berezinskii1971,berezinskii1972,kt1973} and a positive helicity modulus~\cite{fbj1973,swz1993} as the true finite-temperature signatures of excitonic superfluidity. Proving both signatures directly for interacting lattice fermions in fixed canonical sectors requires controlling fermionic statistics alongside long-wavelength phase fluctuations across all length scales.

\subsection{Relation to previous rigorous results}\label{subsec:intro-prior}

The connection with the attractive Hubbard model follows from a particle--hole transformation. Consider two layers of spinless fermions on a finite loopless graph with opposite-sign intralayer hopping \(-w_e\) on layer~\(1\) and \(+w_e\) on layer~\(2\), and purely repulsive on-site interlayer interaction \(+U \sum_x n_{x,1} n_{x,2}\) (\(U > 0\)). Applying the exact unitary particle--hole transformation \(c_{x,2} \leftrightarrow h_x^\dagger\) on the second layer (a direct analog of Shiba's partial particle--hole duality~\cite{shiba1972}) maps the repulsive bilayer Hamiltonian unitarily onto the \emph{attractive spin-\(1/2\) Hubbard model} with identical spin-independent hopping \(-w_e\) for both species and on-site attraction \(-U \sum_x n_{x,1} h_x^\dagger h_x\), up to a sector-dependent constant. Under this exact equivalence:
\begin{enumerate}
  \item Fixed physical electron counts \((N_1, N_2) = (m, V - m)\) in the bilayer map to the spin-balanced canonical sector \(N_\uparrow = N_\downarrow = m\) of the attractive Hubbard model at filling \(m/V\) per spin species (total Hubbard electron density \(2m/V\)).
  \item The neutral interlayer exciton creation operator \(b_x = c_{x,1}^\dagger c_{x,2}\) maps to the on-site spin-singlet Cooper-pair creation operator \(c_{x,\uparrow}^\dagger c_{x,\downarrow}^\dagger\).
  \item The counterflow Peierls twist \((A, -A)\) on the bilayer maps to the standard electromagnetic Peierls twist \((A, A)\) coupled to Cooper pairs, whereas the in-phase bilayer twist \((A, A)\) maps to a spin-dependent twist \((A, -A)\).
\end{enumerate}

Through this duality, rigorous results on the Hubbard model bear directly on the repulsive bilayer. On any connected lattice with real hoppings, Lieb~\cite{lieb1989} used spin-reflection positivity to prove that the attractive ground state at even particle number is a unique spin singlet, while on a connected bipartite lattice with sublattices \(L, L^c\) the half-filled repulsive ground state has spin \(\bigl|\abs{L} - \abs{L^c}\bigr|/2\) and is unique up to spin degeneracy; the dual attractive pseudospin multiplet is a central building block of our construction. Yang's \(\eta\)-pairing eigenstates with ODLRO~\cite{yang1989} and the \(SO(4)\) spin--pseudospin symmetry of Yang and Zhang~\cite{yz1990} clarify this multiplet structure, while Kubo and Kishi~\cite{kubokishi1990} derived finite-temperature susceptibility upper bounds on the spin susceptibility of the attractive model and on the charge and on-site pairing susceptibilities of the half-filled repulsive model on bipartite lattices. For macroscopic sublattice imbalance, Shen and Qiu~\cite{shenqiu1993} (see also~\cite{shen1998,tian2004}) proved zero-temperature ground-state ODLRO across interior fillings of the pseudospin multiplet, and Goto, Koma, and Yoshida~\cite{gky2026} recently proved grand-canonical ground-state ODLRO on the Lieb lattice at the symmetric chemical potential together with thermal nonnegativity of pair correlations in their setting.

Lieb's Problem~1~\cite{lieb1995} asks whether the half-filled repulsive Hubbard model with uniform nearest-neighbor hopping exhibits antiferromagnetic order in the ground state in two dimensions and at positive temperature in \(d \ge 3\), as well as which particle numbers support long-range order in the attractive model. At half filling and sufficiently large \(U/t\), Mishra and Senthilkumar~\cite{ms2026} recently proved ground-state N\'eel order for repulsion (and hence on-site pair ODLRO for attraction) in \(d \ge 2\), relying in two dimensions on the square-lattice spin-\(1/2\) Heisenberg antiferromagnet bound of Chadha et al.~\cite{chadha2026}. At positive temperature, Mishra and Senthilkumar~\cite{ms2026} further obtain pair ODLRO in \(d \ge 4\) in the symmetric grand-canonical Gibbs state, while Goel~\cite{goel2026} reports a macroscopic eigenvalue of the on-site pair correlation matrix in the same grand-canonical ensemble for every \(d \ge 3\) (including the simple cubic lattice); both thermal results hold at half filling on sufficiently large even tori for uniform or near-uniform real nearest-neighbor hoppings, sufficiently large \(U/t\), and \(0 < T \le c_d t^2 / U\).

These grand-canonical half-filled bounds leave open both how pair order behaves in fixed canonical sectors away from half filling and whether the free-energy cost of a phase twist stays positive. Here we fix \(N_\uparrow = N_\downarrow = m\) away from half filling, choose \(U\) small relative to the strong hopping \(2\) and then \(v\) sufficiently small depending on \(U\), and prove for dispersive bands positive counterflow (superfluid) stiffness throughout any prescribed finite ratio of \(\beta v^2 / U\), uniform excitonic ODLRO at all distinct sites in three dimensions, and two-sided algebraic correlation bounds in two dimensions. Simultaneously, at any prescribed non-half rational filling \(p/q\), reassigning which nearest-neighbor bonds carry the strong amplitude \(2\) on the same torus (with the same \(U\) and hopping set \(\{2, v\}\), though not necessarily the same number of strong bonds) replaces this ordered phase by a dispersive dimerized insulator with exponentially decaying correlations at all temperatures, exponentially small twist curvatures at all positive temperatures under bounded aspect ratio, a unique gapped canonical ground state, and a uniform single-particle charge gap for \(v \le U / 10^{15}\).

\subsection{Main theorem}\label{subsec:intro-main}

To state our unified theorem precisely, let \(\Lambda_S = \prod_{i \in I} (\Z / S_i \Z)\) be a periodic torus in dimension \(d = \abs{I} \in \{2, 3\}\) with side lengths \(S_i \ge 3\), vertex set of size \(V = \prod_i S_i\), and positively oriented nearest-neighbor edge set \(E_S = \Lambda_S \times I\). Given a periodic unit cell \(P : I \to \Nat_{>0}\) and repetition counts \(N : I \to \Nat_{>0}\), the repeated box has side lengths \(S_i = P_i N_i\), cell map \(\mathrm{cell}(x)_i = \lfloor x_i / P_i \rfloor \in \Z / N_i \Z\), and graph (\(\ell^1\) periodic) distance \(\dist(x, y) = \sum_{i \in I} \min\bigl((y_i - x_i) \bmod S_i,\, S_i - ((y_i - x_i) \bmod S_i)\bigr)\). A bond-weight assignment \(w : E_P \to \R\) is called \emph{two-valued} with values \(\{t, h\}\) if \(0 < h < t\) and \(\mathrm{range}(w) = \{t, h\}\); it is called \emph{dispersive} if, for both layer signs \(\sigma \in \{-1, 1\}\), every coordinate axis \(a \in I\), every complex energy \(E \in \C\), and every choice of transverse Bloch phases on \(I \setminus \{a\}\), at most \(2 \prod_{i \in I} P_i\) unit-modulus phases \(u\) along axis \(a\) admit a nonzero eigenvector of the periodic Bloch matrix at energy \(E\). In particular, neither layer has a flat single-particle band along any coordinate line.

For any bond assignment \(W\) on \(\Lambda_S\), integer \(0 \le m \le V\), repulsion \(U > 0\), and inverse temperature \(\beta > 0\), let \(G(W, m, U, \beta; x, y)\) denote the zero-field equal-time exciton correlation function in the canonical sector of \(m\) layer-\(1\) electrons and \(V - m\) layer-\(2\) electrons (defined formally in Section~\ref{sec:model}), and let \(\Upsilon(W, m, U, \beta; r, s)\) denote the normalized free-energy curvature with respect to boundary-twist angles \((S_i r_i)_{i \in I}\) on layer~\(1\) and \((S_i s_i)_{i \in I}\) on layer~\(2\). The explicit weak-hopping threshold for the rational-filling insulator of denominator \(q \ge 1\) is
\begin{equation}\label{eq:insulator-cutoff}
  h_\ast(q)
  = \min\!\left\{10^{-10},\;
    \frac{1}{12 \cdot 10^9 q\,\bigl(216(24 q + 2) + 1\bigr)}\right\} > 0.
\end{equation}

\begin{theorem}[Excitonic phases on identical tori]\label{thm:main}
Let \(n \in \{2, 3\}\), let \(0 < \omega \le 1/2\), \(\delta > 0\), and \(B > 1\), and let \(p, q \in \Nat\) satisfy \(0 < p < q\) and \(2p \ne q\). Then there exist a finite coordinate set \(I\) with \(\abs{I} = n\), a distinguished axis \(a \in I\), a periodic unit cell \(P : I \to \Nat_{>0}\) of cell volume \(P_0 = \prod_{i \in I} P_i\), a base scaled inverse temperature \(b \ge 1\), and a repulsion threshold \(\Delta \in (0, 10^{-10}]\) such that for every \(0 < U \le \Delta\) there exists \(u \in (0, h_\ast(q)]\) with the following property: for every \(0 < v \le u\), there exist a periodic nearest-neighbor hopping pattern \(w : E_P \to \R\) and strictly positive constants \(c, j, k, \alpha, \eta, g > 0\) such that \(w\) is two-valued with values \(\{2, v\}\), \(w\) is dispersive, and both conclusions below hold.

\smallskip
\noindent\textup{(1) Ordered phase across the filling and temperature window.}
There exists \(l_0 \in \Nat\) such that for every even integer \(l \ge l_0\), writing \(W^{(l)}\) for the \(l\)-fold periodic repetition of \(w\) on the torus of side lengths \(S_i = P_i l\) and volume \(V = P_0 l^n\), for every integer \(m \in \{0, \dots, V\}\) obeying
\begin{equation}\label{eq:filling-window}
  \delta V \le \abs{2m - V} \le (1 - 2\omega) V,
\end{equation}
and for every inverse temperature \(\beta > 0\) obeying
\begin{equation}\label{eq:temp-window}
  b \le \frac{\beta v^2}{U} \le B b,
\end{equation}
the canonical state in sector \((m, V - m)\) simultaneously satisfies:
\begin{itemize}
  \item \emph{Positive counterflow stiffness (\(n = 2, 3\)):} for every real vector \(r \in \R^I\),
  \begin{equation}\label{eq:main-stiff}
    \Upsilon\bigl(W^{(l)}, m, U, \beta; r, -r\bigr) \ge j \sum_{i \in I} r_i^2.
  \end{equation}
  \item \emph{Three-dimensional excitonic condensation (\(n = 3\)):} for all distinct sites \(x \ne y\),
  \begin{equation}\label{eq:main-3d}
    \re\, G\bigl(W^{(l)}, m, U, \beta; x, y\bigr) \ge c > 0,
  \end{equation}
  the total correlation sum obeys \(\sum_{x, y} \re\, G(x, y) \ge \half c V^2\), and the Hermitian correlation matrix \(G\) has a real eigenvalue \(\mu \ge \half c V\).
  \item \emph{Two-dimensional algebraic order (\(n = 2\)):} for all distinct sites \(x \ne y\) at graph distance \(d = \dist(x, y)\),
  \begin{equation}\label{eq:main-2d}
    \frac{k}{(1 + d)^\eta} \le \re\, G\bigl(W^{(l)}, m, U, \beta; x, y\bigr)
    \le \abs{G\bigl(W^{(l)}, m, U, \beta; x, y\bigr)}
    \le (1 + d)^{-\alpha}.
  \end{equation}
  Moreover, for every pair of distinct unit cells \(o \ne t\) at cell distance \(R = \dist(o, t)\), there exist microscopic sites \(x\) in cell \(o\) and \(y\) in cell \(t\) such that
  \begin{equation}\label{eq:main-2d-cell}
    \re\, G\bigl(W^{(l)}, m, U, \beta; x, y\bigr) \ge \frac{g}{(1 + R)^{10^{-8}}},
  \end{equation}
  and the correlation matrix \(G\) has both total sum at least \(g V^2 / [2 P_0^2 (1 + 2l)^{10^{-8}}]\) and a real eigenvalue
  \begin{equation}\label{eq:main-2d-mode}
    \mu \ge \frac{g V}{2 P_0^2 (1 + 2 l)^{10^{-8}}}.
  \end{equation}
\end{itemize}

\smallskip
\noindent\textup{(2) Comparison with an all-temperature insulator on identical tori at filling \(p/q\).}
Independently of whether \(p/q\) lies inside~\eqref{eq:filling-window}, there exists \(l_1 \in \Nat\) such that for every integer \(l \ge l_1\), on the torus of side lengths \(S_i = 2 q l P_i\) and volume \(V = P_0 (2 q l)^n\), there is an integer \(m\) satisfying \(m q = V p\) and \(0 < m < V\) for which:
\begin{itemize}
  \item all ordered conclusions of part~\textup{(1)} hold for the \((2ql)\)-fold repetition \(W^{(2ql)}\) of \(w\) throughout~\eqref{eq:temp-window}; and
  \item on the same torus \(\Lambda_S\), at the same repulsion \(U\), set of hopping magnitudes \(\{2, v\}\), and canonical sector \((m, V - m)\), the periodic dimer--monomer hopping pattern \(W_{\mathrm{ins}}\) along axis \(a\) is two-valued with values \(\{2, v\}\) and dispersive, yet satisfies, for \emph{every} \(\beta \ge 0\) and every \(k \in \Nat\),
  \begin{equation}\label{eq:main-ins-G}
    \abs{G(W_{\mathrm{ins}}, m, U, \beta; x, y)} \le \frac{512}{2^k}
    \qquad \text{whenever } \dist(x, y) \ge (k + 2)(2q + n - 1),
  \end{equation}
  and, for \emph{every} \(\beta > 0\) and all layer-twist vectors \(r, s \in [-1, 1]^I\) (including both in-phase and counterflow twists),
  \begin{equation}\label{eq:main-ins-stiff}
    \abs{\Upsilon(W_{\mathrm{ins}}, m, U, \beta; r, s)} \le \left(\frac{3}{4}\right)^l.
  \end{equation}
\end{itemize}
\end{theorem}

The remainder of the paper develops the nine companion theorems supporting and complementing Theorem~\ref{thm:main}. Section~\ref{sec:model} defines the microscopic Hamiltonian, verifies its exact duality with the attractive spin-\(1/2\) Hubbard model, and proves four general structural theorems: canonical correlation positivity and comparison of in-phase and counterflow twists (Theorem~\ref{thm:canonical}), the two-dimensional algebraic upper bound and \(o(V)\) occupation bound (Theorem~\ref{thm:plane}), volume-independent positive lower bounds at fixed separation (Theorem~\ref{thm:local-lb}), and the absence of flat bands for every two-valued periodic pattern (Theorem~\ref{thm:dispersive}). Section~\ref{sec:multiplets} establishes exact bipartite ground-state multiplets and quadratic lower bounds on the unsigned correlation sum (Theorem~\ref{thm:multiplet}) alongside uniform interior charge gaps for weakly coupled arrays of finite bipartite clusters (Theorem~\ref{thm:interior-charge}). Section~\ref{sec:ordered} constructs the periodic two-tree and internal-reservoir unit cell and proves the ordered half of Theorem~\ref{thm:main} via virtual superexchange, canonical Fourier projection, and multiscale integer-vortex bounds. Section~\ref{sec:insulator} analyzes the dimer--monomer insulating pattern across all positive temperatures (Theorem~\ref{thm:all-temp}), its gapped canonical ground state (Theorem~\ref{thm:ins-ground}), and ground-state energies across all charge sectors (Theorem~\ref{thm:multi-sector}), completing the comparison on identical tori in Theorem~\ref{thm:main}(2). Section~\ref{sec:discussion} discusses physical implications and open questions, and Appendix~\ref{app:verification} records the complete Lean~4.36.0 formalization concordance and dual-kernel verification (publicly hosted at \url{https://github.com/takkyu2/exciton-bilayer-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25769013}).

\subsection{Scope of the results}\label{subsec:intro-scope}

We record explicitly the boundaries of what is proved. First, both the ordered hopping pattern \(w\) and the insulating pattern \(W_{\mathrm{ins}}\) use finite-period nearest-neighbor bond modulation with two positive amplitudes \(\{2, v\}\) on the square or simple cubic lattice; establishing simultaneous finite-temperature order and positive stiffness at uniform hopping (\(v = 2\)) in fixed non-half-filled sectors remains open. Second, in Theorem~\ref{thm:main}(1) the scaled inverse temperature \(\beta v^2 / U\) ranges over any prescribed finite ratio \([b, B b]\) (\(B > 1\)); we do not claim a uniform lower bound across the entire low-temperature regime \(\beta \to \infty\), nor do we identify a sharp critical temperature, a universal Nelson--Kosterlitz stiffness jump~\cite{nelsonkosterlitz1977}, or an exact critical exponent. Third, in two dimensions the distinct-cell pair bound~\eqref{eq:main-2d-cell} achieves the small exponent \(10^{-8}\), whereas shifting endpoints to arbitrary pairs of physical sites inside the two cells introduces a cell-size-dependent factor into the all-site lower exponent \(\eta = 10^{-8} \cdot 16^{5\sum_i P_i}\), which does not match the McBryan--Spencer upper exponent \(\alpha = [128(1 + 2 B b U / v^2)]^{-1}\). Fourth, when the requested window parameters satisfy \(\delta > 1 - 2\omega\), the interval~\eqref{eq:filling-window} is empty and part~\textup{(1)} holds vacuously on that interval, whereas part~\textup{(2)} still holds non-vacuously at the prescribed rational filling \(m q = V p\) because the proof internally widens \((\omega, \delta)\) to accommodate \(p/q\) before restricting back. Finally, the insulating theorems in Section~\ref{sec:insulator} hold for weak repulsion \(0 < U \le 10^{-10}\) and weak hopping \(0 < h \le h_\ast(q)\) (with the single-particle charge gap \(23 U / 32\) requiring \(h \le U / 10^{15}\)), rather than for arbitrary \(U / t\).

\section{Microscopic Bilayer Model}\label{sec:model}

\subsection{Canonical Hamiltonian}\label{subsec:model-ham}

Let \(X\) be a finite set of \(V = \abs{X}\) lattice sites and let \(g = (X, E, \mathrm{src}, \mathrm{dst}, w)\) be a finite directed graph with edge set \(E\), endpoint maps \(\mathrm{src}, \mathrm{dst} : E \to X\), and real hopping amplitudes \(w_e \in \R\). We call \(g\) \emph{loopless} if \(\mathrm{dst}(e) \ne \mathrm{src}(e)\) for every \(e \in E\), ensuring that no on-site potentials are hidden in the hopping sum.

Fix an arbitrary enumeration of \(X\). The full fermionic Fock space of two spinless layers has basis indexed by pairs \((s_1, s_2) \in \mathcal{P}(X) \times \mathcal{P}(X)\) of subsets of \(X\), of total dimension \(4^V\), retaining all four on-site occupancy states at every vertex. The first subset \(s_1 \subseteq X\) records the occupied electron sites in layer~\(1\), whereas the second subset \(s_2 \subseteq X\) records the \emph{hole} sites in layer~\(2\) relative to a completely filled second layer. Writing \(\varepsilon_x(s) = (-1)^{\abs{\{y \in s : y < x\}}}\) for the single-layer Jordan--Wigner sign and \(s \oplus \{x\}\) for toggling membership of \(x\), the single-layer operators \(a_x^\dagger\) and \(a_x\) satisfy standard canonical anticommutation relations, and the two-layer electron creation operators act on \(\C^{\mathcal{P}(X)} \otimes \C^{\mathcal{P}(X)}\) by
\begin{equation}\label{eq:fermion-ops}
  c_{x,1}^\dagger = a_x^\dagger \otimes I, \qquad
  c_{x,2}^\dagger = (-1)^{\hat N_1} \otimes a_x, \qquad
  c_{x,\ell} = (c_{x,\ell}^\dagger)^\dagger \quad (\ell \in \{1, 2\}),
\end{equation}
where \((-1)^{\hat N_1}\) is the layer-\(1\) fermion-parity matrix with diagonal entry \((-1)^{\abs{s_1}}\). Because layer~\(2\) is encoded in the hole basis, \(c_{x,2}^\dagger\) annihilates a hole (removing \(x\) from \(s_2\)) and thus creates a physical layer-\(2\) electron; the on-site number operators are \(n_{x,1} = c_{x,1}^\dagger c_{x,1} = a_x^\dagger a_x \otimes I\) and \(n_{x,2} = c_{x,2}^\dagger c_{x,2} = I \otimes (I - a_x^\dagger a_x)\). The neutral interlayer exciton creation operator is
\begin{equation}\label{eq:exciton-op}
  b_x = c_{x,1}^\dagger c_{x,2}, \qquad
  b_x b_y^\dagger = (a_x^\dagger a_y) \otimes (a_x^\dagger a_y).
\end{equation}

Given real Peierls bond phases \(A, B : E \to \R\) on the two layers and an interlayer repulsion strength \(U \in \R\), define the directed forward hopping operators
\begin{equation}\label{eq:forward-hop}
  F_\ell(g, \Phi) = \sum_{e \in E} w_e \ee^{\ii \Phi_e}\, c_{\mathrm{dst}(e),\ell}^\dagger c_{\mathrm{src}(e),\ell}
  \qquad (\ell \in \{1, 2\}),
\end{equation}
and the full Fock-space bilayer Hamiltonian
\begin{equation}\label{eq:full-ham}
  H_{\mathrm{full}}(g, U, A, B)
  = -\bigl(F_1(g, A) + F_1(g, A)^\dagger\bigr)
    + \bigl(F_2(g, B) + F_2(g, B)^\dagger\bigr)
    + U \sum_{x \in X} n_{x,1} n_{x,2}.
\end{equation}
Notice that \(H_{\mathrm{full}}\) is Hermitian, preserves the electron number in each layer separately, and contains no interlayer tunneling, no pair-hopping or exchange terms, and no auxiliary bath.

For any integers \(0 \le n, r \le V\), let \(\mathcal{F}_n = \{s \subseteq X : \abs{s} = n\}\), and let \(H_{n,r}(g, U)\) denote the restriction of \(H_{\mathrm{full}}(g, U, 0, 0)\) to the sector \(\mathcal{F}_n \times \mathcal{F}_r\), in which layer~\(1\) has \(n\) physical electrons and layer~\(2\) has \(V - r\) physical electrons. Our primary canonical sector is the balanced electron--hole block \(\mathcal{S}_m = \mathcal{F}_m \times \mathcal{F}_m\) (\(0 \le m \le V\)), where the physical electron numbers are exactly \((m, V - m)\):
\begin{equation}\label{eq:canonical-block}
  \bigl(\sum_{x \in X} n_{x,1}\bigr)\Big\vert_{\mathcal{S}_m} = m\,I, \qquad
  \bigl(\sum_{x \in X} n_{x,2}\bigr)\Big\vert_{\mathcal{S}_m} = (V - m)\,I.
\end{equation}
Write \(H(g, m, U, A, B) = H_{\mathrm{full}}(g, U, A, B)\vert_{\mathcal{S}_m}\). For inverse temperature \(\beta \ge 0\), the canonical heat kernel, partition function, and equal-time exciton two-point function are defined by
\begin{align}
  K(g, m, U, \beta, A, B) &= \exp\!\bigl(-\beta H(g, m, U, A, B)\bigr), \label{eq:heat-K}\\
  Z(g, m, U, \beta, A, B) &= \re\,\Tr K(g, m, U, \beta, A, B), \label{eq:heat-Z}\\
  G(g, m, U, \beta, A; x, y) &= \frac{\Tr\bigl(K(g, m, U, \beta, A, A)\,(b_x b_y^\dagger)\vert_{\mathcal{S}_m}\bigr)}{Z(g, m, U, \beta, A, A)}, \label{eq:G-def}
\end{align}
where \(Z > 0\) for all real \(\beta\) because \(\exp(-\beta H)\) is positive definite. For \(\beta > 0\), the canonical free energy and unnormalized finite-volume curvature along a line of Peierls fields \((s A, s B)\) are
\begin{align}
  F(g, m, U, \beta, A, B) &= -\frac{1}{\beta} \log Z(g, m, U, \beta, A, B), \label{eq:free-def}\\
  \mathrm{curv}(g, m, U, \beta, A, B) &= \left.\frac{\dd^2}{\dd s^2} F(g, m, U, \beta, s A, s B)\right\vert_{s=0}. \label{eq:free-curv}
\end{align}
On a periodic torus \(\Lambda_S = \prod_{i \in I} (\Z / S_i \Z)\) with hopping weights \(W : E_S \to \R\), a layer twist vector \(r \in \R^I\) imposes twisted boundary conditions by placing Peierls phase \(S_i r_i\) on every edge crossing the boundary hyperplane \((x_i \bmod S_i) + 1 = S_i\) along axis \(i\):
\begin{equation}\label{eq:tw-stiff}
\begin{aligned}
  A_{\mathrm{tw}}(r)(x, i) &=
  \begin{cases}
    S_i r_i & \text{if } (x_i \bmod S_i) + 1 = S_i, \\
    0 & \text{otherwise},
  \end{cases} \\
  \Upsilon(W, m, U, \beta; r, s)
  &= \frac{1}{V}\,\mathrm{curv}\bigl(g_W, m, U, \beta, A_{\mathrm{tw}}(r), A_{\mathrm{tw}}(s)\bigr),
\end{aligned}
\end{equation}
where \(g_W\) denotes the nearest-neighbor directed torus graph with weights \(W\) (for brevity we write \(G(W, m, U, \beta, A; x, y) = G(g_W, m, U, \beta, A; x, y)\), omitting \(A\) when \(A = 0\), and similarly \(H(W, m, U, A, B)\)).
The factor \(S_i\) converts a uniform phase gradient \(r_i\) per bond into a total boundary angle \(S_i r_i\), so \(\Upsilon(W, m, U, \beta; r, -r)\) is the standard finite-volume counterflow superfluid stiffness (helicity modulus)~\cite{fbj1973,swz1993} and \(\Upsilon(W, m, U, \beta; r, r)\) is the in-phase charge stiffness. Under the symmetric counterflow twist \((r, -r)\), the neutral exciton operator \(b_x = c_{x,1}^\dagger c_{x,2}\) experiences a relative phase gradient \(2 r_i\) per bond, so \(\Upsilon(W, m, U, \beta; r, -r)\) carries a factor of \(4\) relative to a curvature normalized directly to the exciton phase gradient.

Mao and Chowdhury~\cite{mao2024} use the same opposing layer gauge field to define exciton phase stiffness in an effective theory of isolated narrow bands, deriving upper bounds from the projected diamagnetic response; here the boundary twist acts directly on the full lattice Hamiltonian before any low-energy projection.

\subsection{Attractive Hubbard representation}\label{subsec:model-duality}

Restricting~\eqref{eq:full-ham} to the canonical sector \(\mathcal{S}_m\) for any loopless graph \(g\) immediately reveals the algebraic duality with the attractive spin-\(1/2\) Hubbard model. Let \(O_m(x, y) = (a_x^\dagger a_y)\vert_{\mathcal{F}_m}\) denote the single-species \(m\)-particle hopping matrix, which has purely real matrix entries, and let
\begin{equation}\label{eq:single-kinetic}
  K_1(g, m, A) = \sum_{e \in E} \Bigl(w_e \ee^{\ii A_e}\, O_m(\mathrm{dst}(e), \mathrm{src}(e))
    + w_e \ee^{-\ii A_e}\, O_m(\mathrm{src}(e), \mathrm{dst}(e))\Bigr).
\end{equation}
Because \(\mathrm{dst}(e) \ne \mathrm{src}(e)\), the anticommutation identity \(c_{\mathrm{dst}(e),2}^\dagger c_{\mathrm{src}(e),2} = -I \otimes (a_{\mathrm{src}(e)}^\dagger a_{\mathrm{dst}(e)})\) flips the sign of the layer-\(2\) hopping and conjugates its Peierls phase:
\begin{equation}\label{eq:H-pair}
  H(g, m, U, A, B)
  = -\bigl(K_1(g, m, A) \otimes I + I \otimes K_1(g, m, -B)\bigr)
    + U\!\left(m\,I - \sum_{x \in X} O_m(x, x) \otimes O_m(x, x)\right).
\end{equation}
Writing \(D(g, m, U, A) = K_1(g, m, A) - \half U m\,I\), we have \(\overline{D(g, m, U, A)} = D(g, m, U, -A)\), so the negative Hamiltonian takes the exact tensor-product representation
\begin{equation}\label{eq:kramers-gen}
  -H(g, m, U, A, B)
  = D(g, m, U, A) \otimes I + I \otimes \overline{D(g, m, U, B)}
    + U \sum_{x \in X} O_m(x, x) \otimes \overline{O_m(x, x)}.
\end{equation}
Equation~\eqref{eq:H-pair} is identically the spin-balanced (\(N_\uparrow = N_\downarrow = m\)) attractive spin-\(1/2\) Hubbard Hamiltonian with on-site attraction \(-U\), shifted by the sector constant \(+m U\), with layer-\(1\) electrons playing the role of spin-\(\uparrow\) fermions and layer-\(2\) holes playing the role of spin-\(\downarrow\) fermions. Setting \(B = A\) gives complex-conjugate Peierls phases \((A, -A)\) in the Hubbard hopping factors (a spin-dependent twist, neutral for on-site pairs), whereas setting \(B = -A\) gives identical Peierls phases \((A, A)\) for both \(K_1\) factors (the electromagnetic twist coupled to Cooper pairs, and the counterflow twist in the bilayer).

A related particle--hole correspondence was used by Giuli, Amaricci, and Capone~\cite{giuli2023} in a dynamical mean-field study of a spinful Hubbard bilayer with equal-and-opposite layer hoppings, mapping the counterflow current to the total charge current of a two-orbital model with interorbital attraction and intralayer repulsion; in our spinless bilayer~\eqref{eq:H-pair}, the layer index itself plays the role of spin, so the dual interaction is purely on-site attraction.

\subsection{A Gram inequality for the canonical heat kernel}\label{subsec:model-pos}

The tensor-product representation~\eqref{eq:kramers-gen} yields an exact Gram-positivity property directly in the finite-dimensional canonical block \(\mathcal{S}_m\) whenever \(U \ge 0\) and \(\beta \ge 0\). By a Gram-preserving product approximation to the matrix exponential, for any finite family of bond phases \((A_i)_{i \in J}\) and operators \((M_i)_{i \in J}\) on \(\mathcal{F}_m\),
\begin{equation}\label{eq:heat-gram}
  \sum_{i, j \in J} \Tr\!\Bigl(K(g, m, U, \beta, A_i, A_j)\,(M_i \otimes \overline{M_j})\Bigr) \ge 0.
\end{equation}
Applying~\eqref{eq:heat-gram} to a single phase \(A\) with \(M = O_m(x, y) = \overline{O_m(x, y)}\) establishes positivity of the exciton correlation function (compare the finite-temperature pair-correlation nonnegativity proved in the grand-canonical setting of~\cite{gky2026}, which here is sharpened to a canonical, Peierls-phase-dependent Gram inequality~\eqref{eq:heat-gram} and twist comparison), while applying~\eqref{eq:heat-gram} to the two-element family \(\{A, -A\}\) with \(M_1 = I\), \(M_2 = -I\) and using flux-reversal symmetry \(Z(A, B) = Z(-A, -B)\) yields the comparison of in-phase and counterflow twists \(Z(A, -A) \le Z(A, A)\).

\begin{theorem}[Canonical correlation positivity]\label{thm:canonical}
Let \(g = (X, E, w)\) be any finite loopless graph, \(0 \le m \le \abs{X}\), \(U \ge 0\), \(\beta > 0\), and \(A, B : E \to \R\). Then:
\begin{enumerate}
  \item \(Z(g, m, U, \beta, A, B) > 0\), and the function \(s \mapsto F(g, m, U, \beta, s A, s B)\) is twice continuously differentiable on \(\R\);
  \item for all \(x, y \in X\), the equal-time exciton correlation \(G(g, m, U, \beta, A; x, y)\) is real and nonnegative;
  \item \(F(g, m, U, \beta, A, A) \le F(g, m, U, \beta, A, -A)\), and consequently
  \begin{equation}\label{eq:curv-dom}
    \mathrm{curv}(g, m, U, \beta, A, A) \le \mathrm{curv}(g, m, U, \beta, A, -A).
  \end{equation}
\end{enumerate}
\end{theorem}

On any bipartite loopless graph \(g\) with sublattice bipartition \(L \subseteq X\) (meaning every edge connects \(L\) to \(L^c\)), a sublattice-staggered particle--hole reflection simultaneously maps layer~\(1\) and layer~\(2\) between sectors \(m\) and \(V - m\), giving the exact symmetry
\begin{equation}\label{eq:mirror-sym}
\begin{aligned}
  Z_m(A, B) &= Z_{V-m}(A, B), \qquad \mathrm{curv}_m(A, B) = \mathrm{curv}_{V-m}(A, B), \\
  \re\, G_m(0; x, y) &= \re\, G_{V-m}(0; x, y) \qquad (x \ne y).
\end{aligned}
\end{equation}
This symmetry reduces all ordered-phase estimates below half filling (\(m < V/2\)) to those above half filling (\(m > V/2\)).

\subsection{Planar decay bounds}\label{subsec:model-plane}

In two dimensions, a complex-gauge similarity transformation acting solely on layer~\(1\),
\begin{equation}\label{eq:complex-gauge}
  \mathcal{T}_u = \exp\!\Bigl(\sum_{x \in X} u_x\, O_m(x, x) \otimes I\Bigr)
  \qquad (u : X \to \R),
\end{equation}
commutes with both the layer-\(2\) kinetic energy and the diagonal on-site interaction in~\eqref{eq:H-pair} (sign \(-U\) in \(H\), equivalently \(+U\) in \(-H\)), while scaling the exciton insertion by \(\mathcal{T}_u (b_x b_y^\dagger) \mathcal{T}_u^{-1} = \ee^{u_x - u_y} b_x b_y^\dagger\). Following the McBryan--Spencer complex-gauge method~\cite{mcbryanspencer1977} and its quantum lattice adaptations~\cite{komatasaki1992,bfu2017}, the Hermitian part of the transformed generator suffers an operator-norm shift bounded solely by the layer-\(1\) Dirichlet cost \(2 \beta \sum_{e} \abs{w_e} (\cosh(u_{\mathrm{dst}(e)} - u_{\mathrm{src}(e)}) - 1)\). Evaluating this bound on a radial profile with increments proportional to \(1/(2k + 1)\) around \(x\) on any rectangular two-dimensional torus yields an explicit power-law decay envelope that is completely uniform in \(U\), the fixed canonical sector \(m\), the real Peierls field \(A\), and the torus aspect ratio, together with the absence of macroscopic exciton condensation (matching~\cite{hohenberg1967,komatasaki1992}).

\begin{theorem}[Algebraic upper bounds in two dimensions]\label{thm:plane}
For every \(t \ge 0\), \(\beta \ge 0\), and \(\varepsilon > 0\), there exists a volume threshold \(V_0 \in \Nat\) such that for every two-dimensional torus \(\Lambda_S\) with side lengths \(S_1, S_2 \ge 3\), every hopping assignment \(W : E_S \to \R\) with \(\abs{W_e} \le t\), every canonical sector \(0 \le m \le V\), every \(U \in \R\), and every real Peierls field \(A : E_S \to \R\):
\begin{enumerate}
  \item for all \(x, y \in \Lambda_S\),
  \begin{equation}\label{eq:plane-upper}
    \abs{G(g_W, m, U, \beta, A; x, y)}
    \le \bigl(1 + \dist(x, y)\bigr)^{-1 / [128(1 + \beta t)]};
  \end{equation}
  \item whenever \(V \ge V_0\), every eigenvalue \(\mu \in \C\) of the correlation matrix \(G(g_W, m, U, \beta, A)\) satisfies \(\abs{\mu} < \varepsilon V\).
\end{enumerate}
\end{theorem}

The eigenvalue bound in Theorem~\ref{thm:plane}(2) follows directly from the Gershgorin row-sum estimate: splitting \(\sum_y \abs{G(x, y)}\) into a ball of \(\ell^\infty\) radius \(k\) (at most \((2k + 1)^2\) sites with \(\abs{G(x, y)} \le 1\)) and its exterior (bounded via~\eqref{eq:plane-upper} by \(V (1 + k)^{-1/[128(1 + \beta t)]}\)) makes every row sum strictly less than \(\varepsilon V\) once \(k\) and then \(V_0\) are chosen sufficiently large.

\subsection{Short-distance correlation bounds}\label{subsec:model-local}

On any finite loopless graph \(g\) in which every vertex has at most \(D\) incident edge labels (counting parallel edges), with \(0 \le m \le V\), positive hopping amplitudes \(0 < h \le w_e \le a\), \(U > 0\), and \(\beta \ge r > 0\), finite-temperature Duhamel commutator estimates directly on the Gibbs trace yield a one-step comparison of correlations at neighboring sites: whenever \(x\) and \(v\) are adjacent along an edge of \(g\) and \(v \ne y\),
\begin{equation}\label{eq:edge-move}
  \re\, G(g, m, U, \beta, 0; v, y)
  \le L(r, U, a, h, D)\,\bigl(\re\, G(g, m, U, \beta, 0; x, y)\bigr)^{1/16},
\end{equation}
for an explicit constant \(L(r, U, a, h, D) \ge 1\) independent of the volume and particle number. Under the filling condition \(m(V - m) \ge p V^2\) (\(p > 0\)), starting from a volume-independent nearest-neighbor lower bound and iterating~\eqref{eq:edge-move} along a shortest lattice path gives a strictly positive correlation lower bound at every fixed separation.

\begin{theorem}[Fixed-distance correlation lower bound]\label{thm:local-lb}
For every dimension \(d \in \Nat\) and real numbers \(0 < h < a\), \(U > 0\), \(\beta > 0\), and \(p > 0\), there exists \(c > 0\) such that for every \(d\)-dimensional torus \(\Lambda_S\) with \(S_i \ge 3\), every two-valued hopping assignment \(W : E_S \to \R\) with values \(\{a, h\}\), and every integer \(0 \le m \le V\) satisfying \(m (V - m) \ge p V^2\),
\begin{equation}\label{eq:local-lb}
  c^{16^{\dist(x, y)}} \le \re\, G(g_W, m, U, \beta, 0; x, y)
  \qquad \text{for all } x \ne y.
\end{equation}
\end{theorem}

The same neighboring-site bound~\eqref{eq:edge-move} will be used in Section~\ref{sec:ordered} to propagate a cell-level correlation lower bound (proved on the two mirror trees inside each unit cell) to \emph{every} pair of distinct microscopic lattice sites, at the cost of raising the lower bound to the power \(16^{5 \sum_i P_i}\).

\subsection{Bloch dispersion}\label{subsec:model-disp}

Every periodic hopping pattern with strictly positive weights is automatically free of flat single-particle bands. For a periodic unit cell \(P : I \to \Nat_{>0}\) and \(w : E_P \to \R\), define the weighted translation matrix \((T_i(w))_{xy} = w(y, i)\) if \(x = y + \hat e_i\) (modulo \(P\)) and \(0\) otherwise, and the uniform-gauge Bloch matrix \(B(w, p) = \sum_{i \in I} \bigl(p_i T_i(w) + \overline{p_i} T_i(w)^\dagger\bigr)\) for phases \(p : I \to \C\).

\begin{theorem}[Absence of flat bands]\label{thm:dispersive}
For every finite coordinate set \(I\), every periodic unit cell \(P : I \to \Nat_{>0}\), and every two-valued hopping pattern \(w : E_P \to \R\) with values \(\{t, h\}\) (\(0 < h < t\)), \(w\) is dispersive: for every axis \(a \in I\), transverse phase vector \(k : I \to \C\), energy \(E \in \C\), and layer sign \(\sigma \in \{-1, 1\}\), there exists a finite set \(T \subset \C\) of cardinality at most \(2 \prod_{i \in I} P_i\) such that every unit-modulus phase \(u \in \C\) (\(\abs{u} = 1\)) for which \(B(\sigma w, k[a \mapsto u])\) has eigenvalue \(E\) belongs to \(T\).
\end{theorem}

The proof is immediate and algebraic: because every hopping weight \(\sigma w_e\) is nonzero, \(T_a(\sigma w)\) is a weighted permutation matrix and hence invertible. Writing \(R = \sum_{i \ne a} (k_i T_i(\sigma w) + \overline{k_i} T_i(\sigma w)^\dagger) - E I\), on the unit circle \(\abs{u} = 1\) we have \(\bar u = u^{-1}\), so \(\det\bigl(B(\sigma w, k[a \mapsto u]) - E I\bigr) = 0\) if and only if \(\det\bigl(u^2 T_a(\sigma w) + u R + T_a(\sigma w)^\dagger\bigr) = 0\). The latter determinant is a polynomial of degree \(2 \prod_{i \in I} P_i\) in \(u\) with nonzero leading coefficient \(\det(T_a(\sigma w)) \ne 0\), admitting at most \(2 \prod_{i \in I} P_i\) roots on the unit circle. Thus neither the ordered pattern nor the insulating pattern in Theorem~\ref{thm:main} relies on flat-band degeneracy.

\section{Bipartite Clusters with Weak Intercluster Hopping}\label{sec:multiplets}

The ordered phase of Theorem~\ref{thm:main} is built from strongly coupled bipartite subgraphs (trees) embedded inside each periodic unit cell. Two exact theorems govern these local building blocks: the first characterizes the exact canonical ground-state multiplet and staggered exciton correlation sum on an arbitrary connected bipartite graph with positive hoppings and repulsion, and the second establishes a volume-independent single-particle charge gap when finitely many cluster types are coupled by arbitrary weak inter-cluster bonds of bounded coordination.

\subsection{Ground-state pseudospin multiplets}\label{subsec:mult-window}

Consider a finite loopless directed graph \(g = (X, E, w)\) with positive hoppings \(w_e > 0\) for every \(e \in E\) and repulsion \(U > 0\) that is connected (every pair of vertices \(x, y \in X\) is joined by a finite undirected walk in \(g\)) and bipartite with distinguished sublattice \(L \subseteq X\), meaning the sign function \(\chi_L(x) = +1\) for \(x \in L\) and \(\chi_L(x) = -1\) for \(x \notin L\) satisfies \(\chi_L(\mathrm{dst}(e)) = -\chi_L(\mathrm{src}(e))\) for every \(e \in E\). By swapping \(L\) and \(L^c\) if necessary, we may assume \(\abs{L^c} \le \abs{L}\).

Because \(g\) is bipartite with real hopping amplitudes, the staggered exciton raising operator
\begin{equation}\label{eq:staggered-raise}
  J_+ = \sum_{x \in X} \chi_L(x)\, c_{x,1}^\dagger c_{x,2}
\end{equation}
(the dual of Yang's \(\eta\)-pairing generator~\cite{yang1989}) intertwines consecutive zero-field canonical blocks \(H(g, m, U, 0, 0)\) and \(H(g, m + 1, U, 0, 0)\) identically. Together with the positive definiteness of the canonical ground state's coefficient matrix in Lieb's spin-reflection representation~\cite{lieb1989} in every sector \(0 \le m \le V\), this intertwining law determines the ground-energy plateau and a sum rule for the zero-temperature exciton correlation matrix \(M_m(x, y) = \lim_{\beta \to \infty} G(g, m, U, \beta, 0; x, y)\).

Shen~\cite{shen1996} determined the ground-state pseudospin of the bipartite attractive Hubbard model, and Boretsky, Cohn, and Freericks~\cite{bcf2018} gave a constructive proof of the full pseudospin tower: in our notation, the ground-state pseudospin remains at \((\abs{L} - \abs{L^c})/2\) throughout \(\abs{L^c} \le m \le \abs{L}\) and takes its minimum allowed value \(\abs{m - V/2}\) outside this interval, with the sector shift \(U m\) in~\eqref{eq:H-pair} rendering the plateau degeneracy explicit.

\begin{theorem}[Bipartite ground-state multiplet]\label{thm:multiplet}
Let \(g = (X, E, w)\) be a connected bipartite graph with positive hoppings, \(U > 0\), and sublattice \(L \subseteq X\) satisfying \(\abs{L^c} \le \abs{L}\). Writing \(e(m)\) for the lowest eigenvalue of the Hermitian canonical Hamiltonian \(H(g, m, U, 0, 0)\) (\(0 \le m \le V = \abs{X}\)), the following hold for every \(0 \le m \le V\):
\begin{enumerate}
  \item \emph{Ground-state energy plateau:} \(e(\abs{L^c}) \le e(m)\), with equality \(e(m) = e(\abs{L^c})\) if and only if
  \begin{equation}\label{eq:ground-window}
    \abs{L^c} \le m \le \abs{L}.
  \end{equation}
  In particular, \(e(m)\) decreases strictly for \(m < \abs{L^c}\), is constant across the closed interval \([\abs{L^c}, \abs{L}]\), and increases strictly for \(m > \abs{L}\).
  \item \emph{Zero-temperature correlation limit and exact staggered sum:} for every \(x, y \in X\), the limit \(M_m(x, y) = \lim_{\beta \to \infty} G(g, m, U, \beta, 0; x, y)\) exists, is real and nonnegative, and whenever \(m = k + 1\) with \(\abs{L^c} \le k < \abs{L}\),
  \begin{equation}\label{eq:signed-sum}
    \sum_{x \in X} \sum_{y \in X} \chi_L(x) \chi_L(y)\, M_{k+1}(x, y)
    = \bigl(k + 1 - \abs{L^c}\bigr)\bigl(\abs{L} - k\bigr).
  \end{equation}
  \item \emph{Quadratic growth of the unsigned correlation sum:} for every \(\rho > 0\) such that \(\abs{L^c} + \rho V \le m \le \abs{L} - \rho V\),
  \begin{equation}\label{eq:bulk-sum}
    \sum_{x \in X} \sum_{y \in X} \re\, M_m(x, y) \ge \rho^2 V^2.
  \end{equation}
\end{enumerate}
\end{theorem}

The Casimir identity~\eqref{eq:signed-sum} follows by evaluating the staggered pseudospin norm \(J_+ J_+^\dagger\) on the unique zero-field canonical ground state in sector \(k + 1\): because \(M_m(x, y) \ge 0\) pointwise by Theorem~\ref{thm:canonical}(2), replacing \(\chi_L(x)\chi_L(y) \in \{-1, +1\}\) by \(+1\) can only increase the double sum, yielding~\eqref{eq:bulk-sum} immediately whenever \(m\) lies at macroscopic distance \(\rho V\) from both endpoints of the plateau~\eqref{eq:ground-window}, recovering the zero-temperature ODLRO mechanism of Shen and Qiu~\cite{shenqiu1993}. Physically, a strongly coupled bipartite subgraph with sublattice imbalance \(2 S_{\mathrm{eff}} = \abs{L} - \abs{L^c}\) acts at low energies as a pseudospin-\(S_{\mathrm{eff}}\) multiplet whose \(2 S_{\mathrm{eff}} + 1\) canonical ground states \(m \in [\abs{L^c}, \abs{L}]\) are exactly degenerate.

\subsection{Uniform charge gaps for coupled clusters}\label{subsec:mult-charge}

In a periodic crystal assembled from disjoint strongly coupled clusters (such as bipartite trees, dimers, and isolated monomers) connected by weak bonds of amplitude \(t\), the local pseudospin multiplets remain protected against single-particle charge excitations provided there is a uniform lower bound on the centered cost of adding or removing one electron, independently of the total number of clusters and the geometry of the inter-cluster contact graph.

Formally, fix a finite index set \(\kappa\) of cluster types and a repulsion \(U > 0\). Each cluster type \(K_i\) (\(i \in \kappa\)) consists of a connected bipartite graph \((X_i, E_i, f_i)\) with positive hoppings and majority sublattice \(L_i \subseteq X_i\) (\(\abs{L_i^c} \le \abs{L_i}\)). Given any nonempty finite index set \(T\) of clusters, a type assignment \(\tau : T \to \kappa\), and a bijection \(e : \bigsqcup_{a \in T} X_{\tau(a)} \simeq Z\) onto a global site set \(Z\), the disjoint union of internal strong edges defines an uncoupled cluster graph on \(Z\) with cluster-membership map \(\pi : Z \to T\), lower plateau edge \(m_{\min} = \sum_{a \in T} \abs{L_{\tau(a)}^c}\), and upper plateau edge \(m_{\max} = \sum_{a \in T} \abs{L_{\tau(a)}}\). Let \(g = (Z, R, w)\) be any auxiliary graph of weak bonds satisfying three conditions:
\begin{itemize}
  \item \emph{Inter-cluster:} every bond \(r \in R\) connects two distinct clusters, \(\pi(\mathrm{dst}(r)) \ne \pi(\mathrm{src}(r))\);
  \item \emph{Bounded coordination \(d\):} the number of weak bonds in \(R\) incident on each cluster \(a \in T\), counted with multiplicity, is at most \(d\);
  \item \emph{Normalized weights:} \(\abs{w_r} \le 1\) for all \(r \in R\).
\end{itemize}
Form the assembled bilayer Hamiltonian on \(Z\) by keeping the internal strong edges of each cluster together with the inter-cluster weak edges scaled by \(t \in \R\). For integers \(0 \le n, k \le \abs{Z}\), let \(E(n, k)\) denote the lowest eigenvalue of the multi-sector Hamiltonian \(H_{n, k}\) in the sector with \(n\) layer-\(1\) electrons and \(\abs{Z} - k\) layer-\(2\) electrons, and define the chemically centered excitation cost
\begin{equation}\label{eq:centered-cost}
  D_m(n, k) = E(n, k) - E(m, m) - \frac{U}{2}(n - k).
\end{equation}
In Hubbard variables, \(n - k\) is the spin imbalance; Grover~\cite{grover2026} recently established a rigorous lower bound on the ground-state spin-imbalance energy of the attractive Hubbard model on arbitrary graphs at zero Zeeman field (minimized over particle numbers at fixed chemical potential) whenever \(U > 2(1 + \sqrt{2}) W\), where \(W\) is the operator norm of the matrix of hopping magnitudes. Here we instead compare energies against a prescribed balanced sector \((m, m)\) for arbitrary \(U > 0\) within each cluster type, requiring only the hopping \emph{between} clusters to be sufficiently small.

Say that \((n, k)\) is a \emph{one-particle excitation} of \((m, m)\) if either \(n = m\) and \(\abs{k - m} = 1\), or \(k = m\) and \(\abs{n - m} = 1\). Say that \(m\) satisfies the \emph{interior filling condition} with parameter \(p \in \Nat\) if
\begin{equation}\label{eq:interior-margin}
  \abs{T} \le p (m - m_{\min})
  \qquad \text{and} \qquad
  \abs{T} \le p (m_{\max} - m).
\end{equation}

\begin{theorem}[Uniform interior charge gap]\label{thm:interior-charge}
For every finite family \((K_i)_{i \in \kappa}\) of connected bipartite cluster types at repulsion \(U > 0\), every interior parameter \(p \in \Nat\), and every coordination bound \(d \in \Nat\), there exist constants \(\nu > 0\) and \(\varepsilon > 0\) depending only on \((K_i)_{i \in \kappa}, U, p, d\) such that for every nonempty finite cluster set \(T\), type assignment \(\tau : T \to \kappa\), embedding bijection \(e\), inter-cluster weak graph \(g\) of coordination at most \(d\) with \(\abs{w_r} \le 1\), coupling \(\abs{t} \le \varepsilon\), and canonical integer \(m\) obeying~\eqref{eq:interior-margin}:
\begin{enumerate}
  \item for all \(0 \le n, k \le \abs{Z}\),
  \begin{equation}\label{eq:interior-linear}
    D_m(n, k) \ge 2\nu \abs{n - k} - \nu\bigl(\abs{n - m} + \abs{k - m}\bigr);
  \end{equation}
  \item for every one-particle excitation \((n, k)\) of \((m, m)\), \(D_m(n, k) \ge \nu\);
  \item for any pair of opposite-charge one-particle excitations \((n, k)\) and \((l, r)\) of \((m, m)\) with \(n = k + 1\) and \(r = l + 1\) (adding one electron and removing one electron, possibly in different layers), the total single-particle charge gap obeys
  \begin{equation}\label{eq:interior-gap}
    E(n, k) + E(l, r) - 2 E(m, m) \ge 2\nu > 0.
  \end{equation}
\end{enumerate}
\end{theorem}

Because the constants \(\nu, \varepsilon > 0\) are completely independent of \(\abs{T}\), the placement of clusters, and the global contact graph, Theorem~\ref{thm:interior-charge} guarantees that weak inter-cluster hopping preserves a volume-independent charge gap throughout any interior filling interval of a coupled cluster array. Its proof combines a per-cluster centered full-Fock spectral-gap bound with canonical pressure comparisons, penalized auxiliary Hamiltonians, and a cluster expansion over inter-cluster weak bonds establishing low-energy charge neutrality of the penalized problem for all \(\abs{t} \le \varepsilon\).

\section{Finite-Temperature Excitonic Order}\label{sec:ordered}

We now construct the periodic two-valued hopping pattern \(w\) and trace the proof of Theorem~\ref{thm:main}(1): positive counterflow stiffness in both \(n = 2\) and \(n = 3\), uniform excitonic long-range order and macroscopic correlation eigenvalues in three dimensions, and two-sided algebraic correlation decay with distinct-cell exponent \(10^{-8}\) and a nearly extensive lower bound on the largest correlation eigenvalue in two dimensions.

\subsection{Periodic unit-cell geometry}\label{subsec:ord-cell}

Fix dimension \(n \in \{2, 3\}\), filling margin \(0 < \omega \le 1/2\), minimum distance from half filling \(\delta > 0\), finite inverse-temperature ratio \(B > 1\), and rational comparison target \(0 < p/q < 1\) (\(2p \ne q\)). To guarantee that the ordered pattern also covers \(p/q\) on the same comparison tori of Theorem~\ref{thm:main}(2), set
\begin{equation}\label{eq:widened-window}
  \eta_{p,q} = \frac{\abs{2p - q}}{q} \in (0, 1), \qquad
  \omega_0 = \min\!\left(\omega,\, \frac{1 - \eta_{p,q}}{2}\right) > 0, \qquad
  \delta_0 = \min(\delta,\, \eta_{p,q}) > 0.
\end{equation}
Thus \(\eta_{p,q} \in [\delta_0, 1 - 2\omega_0]\), and every admissible filling in~\eqref{eq:filling-window} automatically satisfies \(\delta_0 \le \abs{2m/V - 1} \le 1 - 2\omega_0\).

The ordered periodic unit cell \(\Omega_{s,r}\) is parameterized by two positive integers \(s \ge 8\) and \(r \ge 1\). First choose \(s > \max(8,\, 1352 \cdot 128 / \omega_0)\), and then choose \(r \ge 1\) sufficiently large depending on \((n, s, \omega_0, \delta_0, B)\). Define the half-arm and full-arm lengths
\begin{equation}\label{eq:arm-lengths}
  c = 4 s r, \qquad \ell_{\mathrm{arm}} = 8 s r,
\end{equation}
and take the rectangular periodic unit cell \(\Omega_{s,r} \subset \Z^n\) with coordinates \(x \in [-\ell_{\mathrm{arm}}, \ell_{\mathrm{arm}}]\), \(y \in [-\ell_{\mathrm{arm}}, \ell_{\mathrm{arm}} + 1]\) (and \(z \in [-\ell_{\mathrm{arm}}, \ell_{\mathrm{arm}}]\) in \(n = 3\)), so that the cell side lengths are
\begin{equation}\label{eq:cell-sides}
  P_x = 16 s r + 1, \qquad
  P_y = 16 s r + 2, \qquad
  (P_z = 16 s r + 1 \text{ for } n = 3),
\end{equation}
with cell volume \(P_0 = \prod_{i \in I} P_i\). Across the central mirror plane separating the lower half \(y \le 0\) (depth \(-y \ge 0\)) from the upper half \(y \ge 1\) (depth \(y - 1 \ge 0\)), the sites of \(\Omega_{s,r}\) form three types of connected components of the strong-bond graph (Figure~\ref{fig:phase-cell}(b)):
\begin{enumerate}
  \item \emph{Two mirror-symmetric subdivided trees.} In each half-cell, a connected bipartite tree starts at the central mirror plane (depth~\(0\)) with main arms extending from \((0, 0)\) along \(\pm x\) (and \(\pm z\) in \(n = 3\)) out to \(\pm \ell_{\mathrm{arm}}\), and two transverse arms branching from \((x, z) = (\pm c, 0)\) out to depth~\(\ell_{\mathrm{arm}}\). The endpoints of the arms sit directly on every outer boundary face of \(\Omega_{s,r}\), while the entire depth-\(0\) cross faces its mirror partner across \(y = 0 \leftrightarrow y = 1\). Along each of the \(2n\) arms, \(2r\) single-edge leaves are attached at the odd lattice positions \(2s - 1 + 4 s j\) (\(0 \le j < 2r\)), spaced by \(4s\) lattice steps, creating a controlled sublattice imbalance scaling linearly in \(r\). By Theorem~\ref{thm:multiplet}, each tree possesses an exact canonical ground-state pseudospin multiplet of effective spin proportional to \(r\), while a specialized small-\(U\) tree estimate yields a local charge cost \(D_m(n, k) \ge \frac{U}{4 b_{\mathrm{geom}}}\abs{n - k}\) throughout its plateau (where \(b_{\mathrm{geom}}\) is a geometric bound on the tree's zero-mode weights).
  \item \emph{Strong separating dimers.} Sites adjacent to the tree branches, leaves, and cell faces (including off-cross mirror-plane pairs in three dimensions) are paired into disjoint nearest-neighbor strong dimers, separating the two trees from unintended strong-bond contacts and ensuring that every contact between the two trees or across cell faces occurs along a weak bond of amplitude \(v\).
  \item \emph{Internal isolated-site reservoir.} All remaining sites inside rectangular blocks far from the tree arms and faces (together with a small number of exceptional isolated sites near the leaf positions) carry \emph{no} strong bonds at all: they are connected to the rest of the lattice solely through nearest-neighbor weak bonds of amplitude \(v\). Because the leaf spacing parameter \(s\) obeys \(\omega_0 s \ge 32\), these isolated lattice sites occupy a fraction at least \(1 - \omega_0\) of the entire unit cell \(\Omega_{s,r}\).
\end{enumerate}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[>=Latex, font=\footnotesize]
  \begin{scope}[xshift=0cm, yshift=0cm]
    \def\pw{6.4}
    \def\ph{4.7}
    \def\xloA{0.64}  
    \def\xhiA{2.69}  
    \def\xloB{3.71}  
    \def\xhiB{5.76}  
    \def\xhalf{3.20} 
    \def\yb{1.35}
    \def\yBb{3.35}
    \def\xpq{2.13}   

    \fill[exbluefill] (\xloA, \yb) rectangle (\xhiA, \yBb);
    \fill[exbluefill] (\xloB, \yb) rectangle (\xhiB, \yBb);

    \draw[exblue, thick] (\xloA, \yb) rectangle (\xhiA, \yBb);
    \draw[exblue, thick] (\xloB, \yb) rectangle (\xhiB, \yBb);

    \draw[midgray, dotted, semithick] (\xhalf, 0) -- (\xhalf, \ph);

    \draw[exverm, densely dashed, thick] (\xpq, 0.05) -- (\xpq, \ph - 0.05);
    \draw[exverm, ultra thick] (\xpq, \yb) -- (\xpq, \yBb);
    \fill[exverm] (\xpq, \yb) circle (1.7pt);
    \fill[exverm] (\xpq, \yBb) circle (1.7pt);

    \draw[midgray, densely dotted] (0, \yb) -- (\xloA, \yb);
    \draw[midgray, densely dotted] (0, \yBb) -- (\xloA, \yBb);

    \draw[line width=0.7pt] (0, 0) rectangle (\pw, \ph);

    \foreach \tx in {0.64, 1.28, 1.92, 2.56, 3.20, 3.84, 4.48, 5.12, 5.76} {
      \draw[line width=0.5pt] (\tx, 0) -- (\tx, 0.09);
      \draw[line width=0.5pt] (\tx, \ph) -- (\tx, \ph - 0.09);
    }
    \foreach \tx in {1.60, 3.20, 4.80} {
      \draw[line width=0.65pt] (\tx, 0) -- (\tx, 0.15);
      \draw[line width=0.65pt] (\tx, \ph) -- (\tx, \ph - 0.15);
    }
    \foreach \ty in {0.675, 1.35, 2.025, 2.68, 3.35, 4.02} {
      \draw[line width=0.5pt] (0, \ty) -- (0.09, \ty);
      \draw[line width=0.5pt] (\pw, \ty) -- (\pw - 0.09, \ty);
    }
    \foreach \ty in {1.35, 3.35} {
      \draw[line width=0.65pt] (0, \ty) -- (0.15, \ty);
      \draw[line width=0.65pt] (\pw, \ty) -- (\pw - 0.15, \ty);
    }

    \node[below=2pt] at (0, 0) {\scriptsize \(0\)};
    \node[below=2pt] at (\xhalf, 0) {\scriptsize \(1/2\)};
    \node[below=2pt] at (\pw, 0) {\scriptsize \(1\)};
    \node[below=2pt, exverm] at (\xpq, 0) {\scriptsize \(p/q\)};
    \node[left=2pt] at (0, 0) {\scriptsize \(0\)};
    \node[left=2pt] at (0, \yb) {\scriptsize \(b\)};
    \node[left=2pt] at (0, \yBb) {\scriptsize \(B b\)};

    \node[below=14pt] at (\pw/2, 0) {\footnotesize Canonical filling \(m / V\)};
    \node[rotate=90] at (-0.82, \ph/2) {\footnotesize Scaled inverse temperature \(\beta v^2 / U\)};

    \node[anchor=north west, font=\footnotesize\bfseries] at (0.14, \ph - 0.10) {(a)};

    \node[exblue, align=center, font=\scriptsize] at (4.74, 2.35) {\textbf{Ordered}\\3D ODLRO\\2D BKT\\\(\Upsilon > 0\,(r\ne 0)\)};
    \node[exblue, align=center, font=\scriptsize] at (1.35, 2.35) {Below\\half\\filling};

    \draw[<->, >=Stealth, line width=0.45pt, midgray] (\xhiA, 0.78) -- (\xloB, 0.78);
    \node[midgray, font=\scriptsize, fill=white, inner sep=1pt] at (\xhalf, 0.44) {\(\abs{2m/V - 1} < \delta\)};

    \fill[exbluefill] (2.56, 4.26) rectangle (2.86, 4.42);
    \draw[exblue, thick] (2.56, 4.26) rectangle (2.86, 4.42);
    \node[anchor=west, font=\scriptsize] at (2.92, 4.34) {Ordered \(w\)};
    \draw[exverm, densely dashed, thick] (2.56, 3.92) -- (2.86, 3.92);
    \node[anchor=west, font=\scriptsize] at (2.92, 3.92) {Insulator \(W_{\mathrm{ins}}\) (\(\beta > 0\))};
  \end{scope}

  \begin{scope}[xshift=7.55cm, yshift=0cm]
    \def\cw{6.4}
    \def\ch{4.7}
    \node[anchor=north west, font=\footnotesize\bfseries] at (-0.12, \ch - 0.04) {(b)};

    \draw[midgray, dashed, line width=0.55pt] (0.72, 0.66) rectangle (5.92, 4.18);

    \fill[exbluefill, opacity=0.7] (0.77, 2.21) rectangle (5.87, 2.63);
    \draw[exblue, dotted, line width=0.5pt] (0.72, 2.42) -- (5.92, 2.42);

    \node[anchor=west, font=\scriptsize, exblue] at (5.97, 2.42) {mirror};

    \draw[exblue, line width=1.45pt] (0.82, 2.63) -- (5.82, 2.63);
    \draw[exblue, line width=1.45pt] (2.02, 2.63) -- (2.02, 4.11);
    \draw[exblue, line width=1.45pt] (4.62, 2.63) -- (4.62, 4.11);
    \foreach \lx in {1.30, 2.74, 3.90, 5.34} {
      \draw[exblue, line width=1.15pt] (\lx, 2.63) -- (\lx, 2.96);
      \fill[exblue] (\lx, 2.96) circle (1.65pt);
    }
    \foreach \ly in {3.18, 3.74} {
      \draw[exblue, line width=1.15pt] (2.02, \ly) -- (1.68, \ly);
      \fill[exblue] (1.68, \ly) circle (1.65pt);
      \draw[exblue, line width=1.15pt] (4.62, \ly) -- (4.96, \ly);
      \fill[exblue] (4.96, \ly) circle (1.65pt);
    }
    \foreach \nx in {0.82, 2.02, 3.32, 4.62, 5.82} {
      \fill[exblue] (\nx, 2.63) circle (1.85pt);
    }
    \fill[exblue] (2.02, 4.11) circle (1.85pt);
    \fill[exblue] (4.62, 4.11) circle (1.85pt);

    \draw[exblue, line width=1.45pt] (0.82, 2.21) -- (5.82, 2.21);
    \draw[exblue, line width=1.45pt] (2.02, 2.21) -- (2.02, 0.73);
    \draw[exblue, line width=1.45pt] (4.62, 2.21) -- (4.62, 0.73);
    \foreach \lx in {1.30, 2.74, 3.90, 5.34} {
      \draw[exblue, line width=1.15pt] (\lx, 2.21) -- (\lx, 1.88);
      \fill[exblue] (\lx, 1.88) circle (1.65pt);
    }
    \foreach \ly in {1.66, 1.10} {
      \draw[exblue, line width=1.15pt] (2.02, \ly) -- (1.68, \ly);
      \fill[exblue] (1.68, \ly) circle (1.65pt);
      \draw[exblue, line width=1.15pt] (4.62, \ly) -- (4.96, \ly);
      \fill[exblue] (4.96, \ly) circle (1.65pt);
    }
    \foreach \nx in {0.82, 2.02, 3.32, 4.62, 5.82} {
      \fill[exblue] (\nx, 2.21) circle (1.85pt);
    }
    \fill[exblue] (2.02, 0.73) circle (1.85pt);
    \fill[exblue] (4.62, 0.73) circle (1.85pt);

    \foreach \mx in {1.06, 2.02, 3.32, 4.62, 5.58} {
      \draw[exverm, densely dashed, line width=0.8pt] (\mx, 2.21) -- (\mx, 2.63);
    }

    \foreach \dx/\dy in {2.36/3.48, 4.28/3.48, 2.36/1.36, 4.28/1.36} {
      \draw[explum, line width=1.2pt] (\dx, \dy - 0.15) -- (\dx, \dy + 0.15);
      \fill[explum] (\dx - 0.042, \dy - 0.15 - 0.042) rectangle (\dx + 0.042, \dy - 0.15 + 0.042);
      \fill[explum] (\dx - 0.042, \dy + 0.15 - 0.042) rectangle (\dx + 0.042, \dy + 0.15 + 0.042);
    }

    \foreach \sx in {2.82, 3.15, 3.49, 3.82} {
      \foreach \sy in {3.34, 3.64, 3.94} {
        \fill[white] (\sx, \sy) circle (1.6pt);
        \draw[black, line width=0.55pt] (\sx, \sy) circle (1.6pt);
      }
      \foreach \sy in {0.90, 1.20, 1.50} {
        \fill[white] (\sx, \sy) circle (1.6pt);
        \draw[black, line width=0.55pt] (\sx, \sy) circle (1.6pt);
      }
    }
    \foreach \sx in {0.98, 1.32} {
      \foreach \sy in {3.34, 3.64, 3.94} {
        \fill[white] (\sx, \sy) circle (1.6pt);
        \draw[black, line width=0.55pt] (\sx, \sy) circle (1.6pt);
      }
      \foreach \sy in {0.90, 1.20, 1.50} {
        \fill[white] (\sx, \sy) circle (1.6pt);
        \draw[black, line width=0.55pt] (\sx, \sy) circle (1.6pt);
      }
    }
    \foreach \sx in {5.32, 5.66} {
      \foreach \sy in {3.34, 3.64, 3.94} {
        \fill[white] (\sx, \sy) circle (1.6pt);
        \draw[black, line width=0.55pt] (\sx, \sy) circle (1.6pt);
      }
      \foreach \sy in {0.90, 1.20, 1.50} {
        \fill[white] (\sx, \sy) circle (1.6pt);
        \draw[black, line width=0.55pt] (\sx, \sy) circle (1.6pt);
      }
    }

    \draw[exblue, line width=1.4pt] (0.72, 0.34) -- (1.08, 0.34);
    \node[anchor=west, font=\scriptsize] at (1.14, 0.34) {Tree (\(2\))};
    \draw[explum, line width=1.2pt] (3.45, 0.34) -- (3.81, 0.34);
    \node[anchor=west, font=\scriptsize] at (3.87, 0.34) {Strong dimer (\(2\))};

    \fill[white] (0.90, 0.02) circle (1.65pt);
    \draw[black, line width=0.55pt] (0.90, 0.02) circle (1.65pt);
    \node[anchor=west, font=\scriptsize] at (1.14, 0.02) {Reservoir sites};
    \draw[exverm, densely dashed, line width=0.85pt] (3.45, 0.02) -- (3.81, 0.02);
    \node[anchor=west, font=\scriptsize] at (3.87, 0.02) {Mirror link (\(v\))};

    \node[above=2pt, font=\scriptsize, midgray] at (3.32, 4.19) {\(P_x = 16 s r + 1\)};
    \node[rotate=90] at (0.46, 2.42) {\scriptsize\color{midgray}\(P_y = 16 s r + 2\)};
  \end{scope}
\end{tikzpicture}
\caption{Proven finite-temperature regime and periodic unit-cell architecture of Theorem~\ref{thm:main}.
\textbf{(a)}~Proven region of excitonic order in the \((m/V, \beta v^2 / U)\) plane for fixed \((n, \omega, \delta, B, p, q)\). Shaded blue regions denote the ordered phase of the two-tree pattern \(w\) on both mirror-symmetric sides of half filling, \(\delta \le \abs{2m/V - 1} \le 1 - 2\omega\) and \(b \le \beta v^2 / U \le B b\) (with \(\Upsilon(r, -r) > 0\) for every \(r \ne 0\)); the central excluded strip obeys \(\abs{2m/V - 1} < \delta\), and unproved exterior regions remain white. Along the vertical rational-filling line \(m/V = p/q\) (dashed vermilion), the ordered phase persists throughout \([b, B b]\) (thick segment) while the dimer--monomer pattern \(W_{\mathrm{ins}}\) on the same torus at the same repulsion \(U\) and hopping set \(\{2, v\}\) exhibits exponential correlation decay for all \(\beta \ge 0\) and exponentially small stiffnesses for all \(\beta > 0\).
\textbf{(b)}~Schematic two-dimensional layout of the periodic unit cell \(\Omega_{s,r}\) of dimensions \((16 s r + 1) \times (16 s r + 2)\). Strong bonds of amplitude \(2\) form two mirror-symmetric subdivided trees reaching every cell face (blue filled circles and bold edges) together with strong separating dimers (plum squares). All other nearest-neighbor bonds have hopping amplitude \(v\), including the links between the two mirror-related trees (dashed vermilion) and all bonds incident on reservoir sites. The reservoir sites (open circles) occupy at least a fraction \(1 - \omega_0\) of the unit cell.}
\label{fig:phase-cell}
\end{figure}

The periodic hopping assignment \(w : E_P \to \R\) places amplitude \(2\) on every open-cell bond whose two endpoints belong to the same cluster (tree or dimer), and places weak amplitude \(v \in (0, 2)\) on every other nearest-neighbor edge of \(\Omega_{s,r}\), including all cell-boundary edges, all contacts between the two mirror trees, and all bonds incident on isolated reservoir sites (in three dimensions, off-cross mirror-plane sites outside the tree and reservoir are paired into strong mirror dimers of amplitude \(2\)). Consequently \(w\) is two-valued with \(\mathrm{range}(w) = \{2, v\}\), and Theorem~\ref{thm:dispersive} guarantees that \(w\) is dispersive in both layers.

\subsection{Effective XY superexchange}\label{subsec:ord-exchange}

Unlike models with explicit pair-transfer interactions (such as Koma's \(\pi\)-flux model~\cite{koma2022}, where dominant nearest-neighbor pair hopping drives low-temperature staggered on-site pair ODLRO in \(d \ge 3\)), pair transfer in~\eqref{eq:full-ham} arises purely through virtual second-order single-fermion hopping.

With \(0 < U \le \Delta\) fixed first and \(0 < v \le u\) chosen sufficiently small depending on \(U\), the energy scales separate cleanly: internal cluster excitations carry centered spectral gaps (with small-\(U\) charge cost linear in \(U\) on the trees and a uniform interior charge gap on assembled cluster arrays via Theorem~\ref{thm:interior-charge}), whereas coherent inter-cluster pair transfer occurs at second order in \(v\) on the superexchange scale \(v^2 / U\). Using local Schrieffer--Wolff conjugation~\cite{bdl2011} and an expansion in the weak intercluster hopping directly on the canonical heat kernel, the proof establishes three structural ingredients uniformly in the torus repetition count \(l\):

\begin{enumerate}
  \item \emph{Ferromagnetic XY superexchange with bounded anisotropy.} Virtual second-order hopping of an electron--hole pair across the central mirror plane couples the two trees inside each cell into a single composite rotor, while second-order hopping across the cell faces couples adjacent cells along every axis \(i \in I\) with an effective ferromagnetic XY exchange \(K_i \asymp a / s\) for \(a = \beta v^2 / U \in [b, B b]\). Specifically, setting \(J_{\mathrm{scale}}(s, a) = a / (1024 s)\), every axis satisfies
  \begin{equation}\label{eq:exchange-anisotropy}
    J_{\mathrm{scale}}(s, a) \le K_i \qquad \text{and} \qquad K_i \le 4 \times 10^7\, K_j
    \qquad (i, j \in I).
  \end{equation}
  The base scaled inverse temperature \(b \ge 1\) is chosen from \(s\) alone so that \(J_{\mathrm{scale}}(s, b)\) meets or exceeds the volume-independent threshold required for the vortex estimates below.

  \item \emph{Exponential tilting of the reservoir.} To project onto an arbitrary canonical filling \(m\) satisfying~\eqref{eq:filling-window} without introducing an external particle bath, we tilt the one-cell reference trace by a chemical field \(F\) (entering through the scaled product \(a F\)) coupled to the cell particle imbalance \(Y = M_{\mathrm{trees}} + \sum_i m_{\mathrm{res}, i}\), where \(i\) indexes the bounded reservoir blocks inside \(\Omega_{s,r}\) (each of size at most \((2s)^3\)) and \(m_{\mathrm{res}, i}\) denotes the occupation of reservoir block \(i\) measured relative to half filling. By~\eqref{eq:mirror-sym} it suffices to treat \(2m > V\), writing \(y = \abs{2m - V}/V \in [\delta_0, 1 - 2\omega_0]\). Because the isolated reservoir sites occupy at least \((1 - \omega_0) P_0\) sites while the two trees have controlled variance, there exists a unique field
  \begin{equation}\label{eq:tilt-range}
    \frac{\delta_0}{2 B b \bigl[1 + (2s)^3\bigr]} \le F \le \frac{128}{\omega_0}
  \end{equation}
  matching the mean cell imbalance at tilt \(a F\) to \(y P_0 / 2\). Notice the exact physical role of both window margins in~\eqref{eq:filling-window}: \(\omega > 0\) prevents saturation of the reservoir (\(F \le 128/\omega_0\)), while \(\delta > 0\) keeps \(F\) strictly positive so the two-tree pseudospin remains in its active interior window with controlled variance relative to the reservoir. Rescaling by \(R = \sqrt{2 \sum_i \mathrm{Var}(m_{\mathrm{res},i})}\) (the variance sum over reservoir blocks), for sufficiently large \(r\) the normalized centered moment-generating function \(A(z) = \mathbb{E}[\ee^{z(Y - \mathbb{E} Y)/R}]\) of the full cell variable \(Y\) approximates \(\ee^{z^2/4}\) arbitrarily closely on fixed disks \(\abs{z} \le c\) and decays uniformly as \(\abs{A(z)} \le \ee^{-1/6}\) throughout the off-center strip \(\abs{\re z} \le 1/4\), \(1 \le \abs{\im z} \le \pi R\).

  \item \emph{Exact fixed-number Fourier extraction and effective angular measure.} Enforcing the two independent canonical particle-number constraints on \((m, V - m)\) via an exact double Fourier sum (with both discrete mesh lengths strictly exceeding \(V\), alongside a mixed discrete--continuous representation) at fixed cell phases converts the microscopic trace into an integral over cell angles \(\theta : (\Z / l\Z)^n \to [-\pi, \pi]\) (approximated on an arbitrarily fine mesh, whose discretization index drops out of all final bounds). Integrating out non-neutral defects and reservoir fluctuations via a convergent cluster expansion yields a positive angular weight close to that of the XY model, with controlled complex corrections from the polymer expansion whose error tolerance \(\gamma \le 10^{-94}\) is absorbed into the effective angular weights once \(r\) is large and \(l\) satisfies the volume threshold \(128\bigl(1 + \pi\sqrt{2(2s)^3 P_0}\bigr) \le \gamma l^n\).
\end{enumerate}

\subsection{Multiscale vortex expansion}\label{subsec:ord-vortex}

From this effective angular representation, the proof executes an unconditional multiscale integer-vortex decomposition inspired by Fr\"ohlich and Spencer~\cite{fs1981}, keeping all integer winding sectors and arbitrary vortex multiplicities without truncation. The lifted edge fields are classified by their integer plaquette curls and winding numbers, with the remaining degrees of freedom integrated as real gradients. At length scales \(r_k = 16^k\), the multiscale estimate incorporates the quantity \(k + (3t - 2k)_+\), where \(t\) is the last merger scale. A closed integer plaquette field supported in a sufficiently small box and having zero flux through every coordinate two-plane admits an integer edge potential supported in a slightly enlarged box. For a localized non-neutral cluster, the quadratic cost of a field realizing its curl in the surrounding neighborhood is at least \(1/484\) on an appropriate annulus.

For any pair of distinct cells \(o \ne t\) and selected trees \(T_o\) in cell \(o\) and \(T_t\) in cell \(t\), define the normalized staggered correlation between the two trees by
\begin{equation}\label{eq:stag-tree-corr}
  \mathcal{C}_{\mathrm{stag}}(o, t)
  = \kappa_0^2 \sum_{x \in T_o} \sum_{y \in T_t}
    \chi_o(x) \chi_t(y)\, \re\, G\bigl(W^{(l)}, m, U, \beta, 0; x, y\bigr),
\end{equation}
where \(\chi_o\) and \(\chi_t\) are the respective sublattice signs on \(T_o\) and \(T_t\), and \(\kappa_0\) is the transverse pseudospin normalization satisfying \(\kappa_0^2 \abs{T_o}^2 \le [4(4s + 1)]^2\). Combining the multiscale vortex bound with the finite-Fourier canonical projection yields the correlation bounds in both dimensions:
\begin{itemize}
  \item \emph{Three-dimensional excitonic condensation (\(n = 3\)).} In three dimensions, the discrete lattice Green function is bounded uniformly in separation, so integrating out real gradients with two fixed cell endpoints yields a distance-independent lower bound \(\mathcal{C}_{\mathrm{stag}}(o, t) \ge 1/2\) for all distinct cells \(o \ne t\) (taking corresponding trees in each cell). Because every microscopic exciton correlation \(\re\, G(x, y)\) is nonnegative (Theorem~\ref{thm:canonical}(2)), replacing \(\chi_o(x)\chi_t(y)\) by \(+1\) and using \(\kappa_0^2 \abs{T_o}^2 \le [4(4s + 1)]^2\) bounds the unsigned double sum over \(T_o \times T_t\) below by \((1/2) / [4(4s + 1)]^2\) times \(\abs{T_o}^2\). Finally, applying the neighboring-site bound~\eqref{eq:edge-move} along at most \(5 \sum_{i \in I} P_i\) lattice steps (evaluated at fixed reference time \(r_0 = U / v^2 \le \beta\)) propagates this lower bound to \emph{every} distinct pair of physical sites \(x \ne y\) with the explicit volume-, filling-, and temperature-independent constant
  \begin{equation}\label{eq:cubic-lb}
    c = \left(\frac{1}{2\,[4(4s + 1)]^2\, L(U / v^2, U, 2, v, 6)^2}\right)^{16^{5 \sum_i P_i}} > 0.
  \end{equation}

  \item \emph{Two-dimensional two-sided algebraic decay (\(n = 2\)).} In two dimensions, the number \(k(R)\) of successive scales in the two-center integration separating cell endpoints \(o\) and \(t\) at cell distance \(R = \dist(o, t)\) grows at most logarithmically with distance, obeying \(2^{k(R)} \le 1 + R\). Controlling the canonical number-projection ratio and the microscopic correlation insertion simultaneously at each integration scale keeps the multiplicative per-scale loss at most \(1 + 10^{-9} \le 2^{10^{-8}}\). Keeping the numerator exact without introducing a distance-independent additive error yields the normalized staggered tree correlation bound \(\mathcal{C}_{\mathrm{stag}}(o, t) \ge (1/10)(1 + R)^{-10^{-8}}\). Taking the maximum over pairs of sites in \(T_o \times T_t\) avoids intracell site shifts and immediately gives the distinct-cell pair bound~\eqref{eq:main-2d-cell} with
  \begin{equation}\label{eq:seed-lb}
    g = \frac{1}{10\,[4(4s + 1)]^2} > 0.
  \end{equation}
  Applying at most \(5 \sum_{i \in I} P_i\) steps of the neighboring-site bound~\eqref{eq:edge-move} to reach arbitrary distinct physical sites \(x \ne y\) at site distance \(d = \dist(x, y) \ge R\) (using \(2 + R \le 2(1 + d)\)) produces the all-site lower bound~\eqref{eq:main-2d} with explicit exponent and prefactor
  \begin{equation}\label{eq:planar-lb}
    \eta = 10^{-8} \cdot 16^{5 \sum_i P_i}, \qquad
    k = 2^{-\eta} \left(\frac{1}{10\,[4(4s + 1)]^2\, L(U / v^2, U, 2, v, 4)^2}\right)^{16^{5 \sum_i P_i}} > 0.
  \end{equation}
  Meanwhile, since every inverse temperature in~\eqref{eq:temp-window} satisfies \(\beta \le B b U / v^2\) and \(\abs{w_e} \le 2\), Theorem~\ref{thm:plane}(1) directly gives the companion upper bound \(\abs{G(x, y)} \le (1 + d)^{-\alpha}\) with uniform positive exponent
  \begin{equation}\label{eq:upper-power}
    \alpha = \frac{1}{128\bigl(1 + 2 B b U / v^2\bigr)} > 0.
  \end{equation}
\end{itemize}

\subsection{Counterflow helicity modulus}\label{subsec:ord-stiff}

For multiband superconductors, Hazra, Verma, and Randeria~\cite{hvr2019} bounded the superfluid stiffness from above by the diamagnetic spectral weight, while Gao, Han, and Khalaf~\cite{ghk2026} recently obtained complementary ground-state lower bounds for finite frustration-free systems by bootstrapping reduced density matrices, with applications to projected flat-band Hubbard models obeying the uniform pairing condition. By contrast, the bound below is uniform in volume at positive temperature and follows directly from the free-energy cost of a twist in the number-projected trace with all dispersive bands retained.

Under twisted counterflow boundary conditions \((\rho, -\rho)\) with \(\rho \in \R^I\), the effective angular representation acquires a uniform phase gradient proportional to \(\rho_i\) across each cell boundary. Controlling the symmetric finite-difference drop of the number-projected partition function via the same multiscale vortex expansion, converting it into a free-energy curvature lower bound, and passing from small finite increments to the genuine second derivative at zero (which exists by Theorem~\ref{thm:canonical}(1)) establishes the positive counterflow stiffness bound~\eqref{eq:main-stiff} simultaneously in dimensions \(n = 2\) and \(n = 3\), with the explicit constant
\begin{equation}\label{eq:stiff-lb}
  j = \frac{1}{4000\,(B b U / v^2)\, P_0} > 0,
\end{equation}
using the mirror symmetry~\eqref{eq:mirror-sym} to transfer the bound identically between \(m > V/2\) and \(m < V/2\). Notice that because \(\beta v^2 / U \in [b, B b]\), the scaling \(j \propto v^2 / (U P_0)\) reflects the physical superexchange stiffness scale \(v^2 / U\) per unit cell.

\subsection{Correlation-matrix eigenvalues}\label{subsec:ord-eigs}

The correlation-matrix eigenvalue lower bounds in Theorem~\ref{thm:main}(1) follow from Hermiticity and pointwise nonnegativity of \(G\). On any finite torus \(\Lambda_S\) of volume \(V \ge 2\), the zero-field correlation matrix \(C_{xy} = G(W^{(l)}, m, U, \beta, 0; x, y)\) is Hermitian with real nonnegative entries (Theorem~\ref{thm:canonical}(2)), so testing the spectral decomposition against the uniform vector \(u_x \equiv 1\) gives \(\sum_{x, y} \re\, C_{xy} \le \mu_{\max} V\), where \(\mu_{\max}\) is the largest real eigenvalue of \(C\).
\begin{itemize}
  \item In \(n = 3\), summing~\eqref{eq:main-3d} over all \(V(V - 1) \ge \half V^2\) ordered distinct site pairs gives \(\sum_{x,y} \re\, C_{xy} \ge \half c V^2\) and hence \(\mu_{\max} \ge \half c V\) (macroscopic Yang ODLRO~\cite{yang1962}).
  \item In \(n = 2\), every pair of distinct unit cells \(o \ne t\) in \((\Z / l\Z)^2\) has cell distance \(\dist(o, t) \le 2 l\), so~\eqref{eq:main-2d-cell} provides at least one pair \((x, y)\) in cells \((o, t)\) with \(\re\, C_{xy} \ge g (1 + 2 l)^{-10^{-8}}\). Summing over all \(l^2 (l^2 - 1) \ge \half l^4 = \half (V / P_0)^2\) ordered distinct cell pairs yields \(\sum_{x, y} \re\, C_{xy} \ge \frac{g V^2}{2 P_0^2 (1 + 2 l)^{10^{-8}}}\) and therefore the nearly extensive lower bound~\eqref{eq:main-2d-mode} on the largest eigenvalue. The largest eigenvalue nevertheless remains \(o(V)\) by Theorem~\ref{thm:plane}(2).
\end{itemize}

\section{Insulating Phases at Rational Filling}\label{sec:insulator}

We now show that at any prescribed non-half rational filling \(0 < p/q < 1\) (\(2p \ne q\)), keeping the same lattice, set of two positive hopping magnitudes, uniform repulsion, and canonical particle numbers while reassigning which nearest-neighbor bonds carry the strong amplitude \(2\) (without requiring equal strong-bond multiplicities) destroys excitonic order at \emph{every} temperature and produces a gapped dimerized insulator without excitonic order.

\subsection{Periodic dimer--monomer lattice}\label{subsec:ins-array}

Fix \(0 < p < q\) with \(2p \ne q\), dimension \(d = \abs{I} \in \{2, 3\}\), and a distinguished coordinate axis \(a \in I\). Define the one-dimensional periodic unit cell \(P_{\mathrm{dim}} : I \to \Nat_{>0}\) by \(P_{\mathrm{dim}, a} = 2q\) and \(P_{\mathrm{dim}, i} = 1\) for all \(i \ne a\). Set \(k_{p,q} = 2 \min(p, q - p)\), so that \(2 k_{p,q} < 2q\) strictly because \(2p \ne q\). An oriented edge \(e = (x, i) \in E_{P_{\mathrm{dim}}}\) is declared \emph{strong} if
\begin{equation}\label{eq:strong-dimer}
  i = a, \qquad x_a \bmod 2q < 2 k_{p,q}, \qquad \text{and} \qquad (x_a \bmod 2q) \text{ is even}.
\end{equation}
Assign hopping amplitude \(2\) to every strong edge and weak amplitude \(h \in (0, 2)\) to every remaining edge of \(E_{P_{\mathrm{dim}}}\) (including all inter-dimer bonds along axis \(a\), all bonds incident to monomer sites, and all bonds transverse to axis \(a\)). Thus each \(2q\)-site cell contains exactly \(k_{p,q} = 2 \min(p, q - p)\) disjoint nearest-neighbor strong dimers and \(2\abs{q - 2p} \ge 2\) monomer sites (Figure~\ref{fig:insulator}(b)). Repeating this unit cell \(N_i \ge 3\) times along each axis \(i \in I\) produces a torus of volume \(V = 2q \prod_{i \in I} N_i\), on which we fix the exact canonical filling
\begin{equation}\label{eq:ins-filling}
  m = 2p \prod_{i \in I} N_i, \qquad \text{so that } m q = V p \text{ and } 0 < m < V.
\end{equation}
Because the mean filling per enlarged \(2q\)-site translation cell is the integer \(2p\) for both layer-\(1\) electrons and layer-\(2\) holes (corresponding to \(2p\) layer-\(1\) electrons and \(2(q - p)\) layer-\(2\) electrons per \(2q\)-site cell), this rational microscopic filling is consistent with the commensurability requirement for a unique gapped ground state under the crystal's actual translation symmetry~\cite{oshikawa2000}.

The origin of the insulating gap is transparent at \(h = U = 0\). Each strong dimer has bonding orbital energy \(-2\) and antibonding orbital energy \(+2\), whereas each monomer site sits at energy \(0\). In the electron--hole canonical sector \(\mathcal{S}_m\) (which has an average of \(2p\) layer-\(1\) electrons and \(2p\) layer-\(2\) holes per \(2q\)-site cell, realized cell by cell in the unperturbed ground configuration):
\begin{itemize}
  \item If \(2p < q\), then \(k_{p,q} = 2p\), so the \(2p\) electrons (and \(2p\) holes) per cell completely fill all \(2p\) dimer bonding orbitals at energy \(-2\), leaving all \(2(q - 2p)\) monomer orbitals at energy \(0\) and all \(2p\) antibonding orbitals at energy \(+2\) empty.
  \item If \(2p > q\), then \(k_{p,q} = 2(q - p)\) and \(2p = 2(q - p) + 2(2p - q)\), so the \(2p\) electrons (and \(2p\) holes) per cell completely fill all \(2(q - p)\) dimer bonding orbitals at energy \(-2\) \emph{and} all \(2(2p - q)\) monomer orbitals at energy \(0\), leaving only the \(2(q - p)\) antibonding orbitals at energy \(+2\) empty.
\end{itemize}
In both cases the unperturbed canonical ground state is unique, and the gap between the highest occupied and lowest unoccupied orbitals is \(2\). We choose the unperturbed midgap chemical potential
\begin{equation}\label{eq:midgap-mu}
  \lambda_{p,q} =
  \begin{cases}
    -1 & \text{if } 2p < q, \\
    +1 & \text{if } 2p > q.
  \end{cases}
\end{equation}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[>=Latex, font=\footnotesize]
  \begin{scope}[xshift=0cm, yshift=0cm]
    \def\pw{6.4}
    \def\ph{4.6}
    \fill[exvermfill, opacity=0.65] (0, 0) -- (3.2, 0) -- (6.4, 0) -- (6.4, 3.833) -- (3.2, 2.875) -- (0, 3.833) -- cycle;
    \fill[exbluefill, opacity=0.85] (0, 0) -- (3.2, 0) -- (6.4, 0) -- (6.4, 0.958) -- (3.2, 0) -- (0, 0.958) -- cycle;

    \draw[exblue, thick] (0, 0.958) -- (3.2, 0) -- (6.4, 0.958);
    \foreach \tval in {-6, -4, -2, 0, 2, 4, 6} {
      \pgfmathsetmacro{\xx}{3.2 + 0.4 * \tval}
      \pgfmathsetmacro{\yy}{7.6667 * abs(\tval) / 64}
      \fill[exblue] (\xx, \yy) circle (1.5pt);
    }

    \draw[exverm, densely dashed, thick] (0, 3.833) -- (3.2, 2.875) -- (6.4, 3.833);
    \foreach \tval in {-7, -5, -3, -1, 1, 3, 5, 7} {
      \pgfmathsetmacro{\xx}{3.2 + 0.4 * \tval}
      \pgfmathsetmacro{\yy}{7.6667 * (0.375 + abs(\tval) / 64)}
      \fill[exverm] (\xx - 0.045, \yy - 0.045) rectangle (\xx + 0.045, \yy + 0.045);
    }

    \draw[<->, >=Stealth, exverm, line width=0.65pt] (3.6, 0.04) -- (3.6, 2.94);
    \node[anchor=west, exverm, font=\scriptsize, align=left] at (3.70, 1.88) {\(\ge \tfrac{25}{64}\)\\(\(D/U \ge \tfrac{23}{64}\))};

    \draw[line width=0.7pt] (0, 0) rectangle (\pw, \ph);

    \foreach \tval in {-6, -4, -2, 0, 2, 4, 6} {
      \pgfmathsetmacro{\xx}{3.2 + 0.4 * \tval}
      \draw[line width=0.55pt] (\xx, 0) -- (\xx, 0.12);
      \draw[line width=0.55pt] (\xx, \ph) -- (\xx, \ph - 0.12);
    }
    \foreach \yp in {0.1, 0.2, 0.3, 0.4, 0.5} {
      \pgfmathsetmacro{\yy}{7.6667 * \yp}
      \draw[line width=0.55pt] (0, \yy) -- (0.12, \yy);
      \draw[line width=0.55pt] (\pw, \yy) -- (\pw - 0.12, \yy);
    }

    \node[below=2pt] at (0.8, 0) {\scriptsize \(-6\)};
    \node[below=2pt] at (1.6, 0) {\scriptsize \(-4\)};
    \node[below=2pt] at (2.4, 0) {\scriptsize \(-2\)};
    \node[below=2pt] at (3.2, 0) {\scriptsize \(0\)};
    \node[below=2pt] at (4.0, 0) {\scriptsize \(2\)};
    \node[below=2pt] at (4.8, 0) {\scriptsize \(4\)};
    \node[below=2pt] at (5.6, 0) {\scriptsize \(6\)};
    \node[left=2pt] at (0, 0) {\scriptsize \(0\)};
    \node[left=2pt] at (0, 1.533) {\scriptsize \(0.2\)};
    \node[left=2pt] at (0, 3.067) {\scriptsize \(0.4\)};
    \node[left=2pt] at (0, 4.600) {\scriptsize \(0.6\)};

    \node[below=14pt] at (\pw/2, 0) {\footnotesize Change in layer imbalance \(T = n + r - 2m\)};
    \node[rotate=90] at (-0.88, \ph/2) {\footnotesize Shifted sector energy \(D_\lambda(n, r) / U\)};

    \node[anchor=north west, font=\footnotesize\bfseries] at (0.14, \ph - 0.10) {(a)};

    \draw[exverm, densely dashed, thick] (1.02, 4.28) -- (1.38, 4.28);
    \fill[exverm] (1.20 - 0.045, 4.28 - 0.045) rectangle (1.20 + 0.045, 4.28 + 0.045);
    \node[anchor=west, font=\scriptsize] at (1.44, 4.28) {\(\abs{Q} = 1\): \(\tfrac{3}{8} + \tfrac{\abs{T}}{64}\)};
    \draw[exblue, thick] (4.06, 4.28) -- (4.42, 4.28);
    \fill[exblue] (4.24, 4.28) circle (1.5pt);
    \node[anchor=west, font=\scriptsize] at (4.48, 4.28) {\(Q = 0\): \(\tfrac{\abs{T}}{64}\)};
  \end{scope}

  \begin{scope}[xshift=7.55cm, yshift=0cm]
    \def\cw{6.4}
    \def\ch{4.6}
    \node[anchor=north west, font=\footnotesize\bfseries] at (-0.12, \ch - 0.02) {(b)};

    \node[anchor=west, font=\scriptsize, midgray] at (0.55, 4.48) {Unit cell along axis \(a\) (\(p/q = 1/3,\; 2q = 6\))};

    \draw[midgray, dashed, line width=0.5pt] (0.55, 2.78) rectangle (5.95, 3.68);

    \draw[exverm, densely dashed, line width=0.8pt] (0.20, 3.30) -- (0.95, 3.30);
    \draw[exverm, densely dashed, line width=0.8pt] (1.85, 3.30) -- (2.65, 3.30);
    \draw[exverm, densely dashed, line width=0.8pt] (3.55, 3.30) -- (4.45, 3.30);
    \draw[exverm, densely dashed, line width=0.8pt] (4.45, 3.30) -- (5.45, 3.30);
    \draw[exverm, densely dashed, line width=0.8pt] (5.45, 3.30) -- (6.20, 3.30);

    \foreach \sx in {0.95, 1.85, 2.65, 3.55, 4.45, 5.45} {
      \draw[exverm, dotted, line width=0.7pt] (\sx, 3.06) -- (\sx, 3.60);
    }

    \fill[exbluefill, rounded corners=3pt] (0.75, 3.10) rectangle (2.05, 3.50);
    \fill[exbluefill, rounded corners=3pt] (2.45, 3.10) rectangle (3.75, 3.50);
    \draw[exblue, line width=1.8pt] (0.95, 3.30) -- (1.85, 3.30);
    \draw[exblue, line width=1.8pt] (2.65, 3.30) -- (3.55, 3.30);

    \foreach \sx/\lbl in {0.95/0, 1.85/1, 2.65/2, 3.55/3} {
      \fill[exblue] (\sx, 3.30) circle (2.2pt);
      \node[font=\scriptsize] at (\sx, 2.94) {\(\lbl\)};
    }
    \foreach \sx/\lbl in {4.45/4, 5.45/5} {
      \fill[white] (\sx, 3.30) circle (2.2pt);
      \draw[black, line width=0.8pt] (\sx, 3.30) circle (2.2pt);
      \node[font=\scriptsize] at (\sx, 2.94) {\(\lbl\)};
    }
    \node[above=3pt, font=\scriptsize, exblue] at (2.25, 3.69) {\(2p = 2\) strong dimers (\(2\))};
    \node[above=3pt, font=\scriptsize] at (4.95, 3.69) {monomer sites};

    \node[anchor=west, font=\scriptsize, midgray] at (0.55, 2.46) {Unperturbed single-cell spectrum (\(h = U = 0\))};

    \draw[->, >=Stealth, line width=0.55pt] (0.80, 0.38) -- (0.80, 2.26);
    \node[left=2pt, font=\scriptsize] at (0.80, 0.65) {\(-2\)};
    \node[left=2pt, font=\scriptsize] at (0.80, 1.33) {\(0\)};
    \node[left=2pt, font=\scriptsize] at (0.80, 2.01) {\(+2\)};

    \fill[exbluefill, opacity=0.55] (1.05, 0.65) rectangle (4.55, 1.33);

    \draw[exblue, line width=1.4pt] (1.20, 0.65) -- (2.15, 0.65);
    \draw[exblue, line width=1.4pt] (2.40, 0.65) -- (3.35, 0.65);
    \fill[exblue] (1.675, 0.65) circle (2.2pt);
    \fill[exblue] (2.875, 0.65) circle (2.2pt);
    \node[anchor=west, font=\scriptsize, exblue] at (4.65, 0.65) {filled (\(2p\))};

    \draw[black, line width=1.0pt] (3.60, 1.33) -- (4.50, 1.33);
    \fill[white] (3.90, 1.33) circle (2.2pt);
    \draw[black, line width=0.7pt] (3.90, 1.33) circle (2.2pt);
    \fill[white] (4.20, 1.33) circle (2.2pt);
    \draw[black, line width=0.7pt] (4.20, 1.33) circle (2.2pt);
    \node[anchor=west, font=\scriptsize] at (4.65, 1.33) {empty (\(2(q-2p)\))};

    \draw[midgray, line width=1.0pt] (1.20, 2.01) -- (2.15, 2.01);
    \draw[midgray, line width=1.0pt] (2.40, 2.01) -- (3.35, 2.01);
    \node[anchor=west, font=\scriptsize, midgray] at (4.65, 2.01) {antibonding};

    \draw[<->, >=Stealth, exblue, line width=0.65pt] (3.85, 0.69) -- (3.85, 1.29);
    \node[anchor=east, font=\scriptsize, exblue] at (3.78, 0.99) {gap \(2\)};
    \node[below=1pt, font=\scriptsize, midgray] at (3.40, 0.34) {canonical gap \(\ge 1/2000\) (Theorem~\ref{thm:ins-ground})};
  \end{scope}
\end{tikzpicture}
\caption{Ground-state energies in different charge sectors and microscopic structure of the rational-filling dimerized insulator.
\textbf{(a)}~Piecewise-linear lower bounds of Theorem~\ref{thm:multi-sector} (for \(0 < U \le 10^{-10}\) and \(0 < h \le U / 10^{15}\)) on the chemically shifted energy \(D_\lambda(n, r) = E(n, r) - E(m, m) - \half U(n - r) - \frac{\lambda U}{32}(n + r - 2m)\) versus change in layer imbalance \(T = n + r - 2m\). Neutral sectors (\(Q = n - r = 0\), solid blue line and circles) obey \(D_\lambda / U \ge \abs{T}/64\), while charge-imbalanced sectors (\(\abs{Q} = 1\), dashed vermilion line and squares) are lifted above \(3/8 + \abs{T}/64\), giving \(D_\lambda / U \ge 25/64\) (centered cost \(D \ge 23 U / 64\) and total single-particle charge gap \(\ge 23 U / 32\)) at \(\abs{T} = 1\). Shaded regions mark energies excluded by the respective lower bounds.
\textbf{(b)}~Periodic dimer--monomer unit cell along axis \(a\) illustrated for \(p/q = 1/3\) (\(2q = 6\)): two strong dimers of amplitude \(2\) (sites \(0\)--\(1\) and \(2\)--\(3\), solid blue) and two monomer sites (sites \(4\) and \(5\), open circles) coupled by weak hopping \(h\) (dashed/dotted vermilion). Below: the unperturbed orbital spectrum showing the gap of size \(2\) separating the \(2p\) filled bonding orbitals from the \(2(q - 2p)\) empty monomer orbitals (for \(2p > q\), the monomer orbitals are filled and separated by the same gap of \(2\) from the empty antibonding orbitals).}
\label{fig:insulator}
\end{figure}

\subsection{Exponential decay at all temperatures}\label{subsec:ins-alltemp}

To control the dimer--monomer array at \emph{all} temperatures simultaneously without leaving an intermediate-temperature gap, we split \(\beta \ge 0\) at the explicit crossover inverse temperature \(\beta_0(q) = 10^9 q\) and fix \(0 < U \le 10^{-10}\) and \(0 < h \le h_\ast(q)\) (from~\eqref{eq:insulator-cutoff}) once and for all, independently of the box dimensions \(N_i \ge 3\) and temperature \(\beta\):
\begin{itemize}
  \item \emph{High-temperature regime.} Because every bond crossing a cell boundary carries weak hopping \(h \le h_\ast(q)\), a convergent weak-bond expansion in powers of \(\beta h\) establishes exponential clustering \(\abs{G(x, y)} \le 512 \cdot 2^{-R}\) with \(R = \dist(\mathrm{cell}(x), \mathrm{cell}(y))\) throughout \(0 \le \beta \le 10^9 q\) for all \(N_i \ge 3\); for every fixed aspect-ratio constant \(K\), all sufficiently large \(n \ge n_0\) with \(n \le N_i \le K n\), every \(0 < \beta \le 10^9 q\), and all bounded twist directions \(\norm{r}_\infty, \norm{s}_\infty \le 1\), it yields \(\abs{\Upsilon(r, s)} \le (3/4)^n\).
  \item \emph{Low-temperature regime (\(\beta \ge 10^9 q\)).} Rotating into the single-cell orbital basis of dimer bonding, dimer antibonding, and monomer states isolates the unique unperturbed ground state with a centered excitation penalty of at least \(1\) per orbital defect (and a minimum number-preserving promotion energy of \(2\)). Using a complex-trace expansion and local canonical coefficient extraction with \(\abs{h}, \abs{U} \le 10^{-10}\), we obtain \(\abs{G(x, y)} \le 512 \cdot 4^{-R}\) (with \(R = \dist(\mathrm{cell}(x), \mathrm{cell}(y))\)) for all \(N_i \ge 3\), and \(\abs{\Upsilon(r, s)} \le 6 V^2 \cdot 4^{-n}\) whenever \(n \le N_i\) for every axis and \(\norm{r}_\infty, \norm{s}_\infty \le 1\), which in turn drops below \((3/4)^n\) for \(n \ge n_0\) under bounded aspect ratios \(n \le N_i \le K n\).
\end{itemize}
Matching the two regimes at \(\beta = 10^9 q\) and applying the Gershgorin row-sum bound over the \(2q\)-site cell volume yields the all-temperature insulating theorem.

\begin{theorem}[All-temperature rational-filling insulator]\label{thm:all-temp}
Let \(0 < p < q\) with \(2p \ne q\), \(2 \le d = \abs{I} \le 3\), \(a \in I\), \(0 < U \le 10^{-10}\), and \(0 < h \le h_\ast(q)\). Let \(w_{\mathrm{dim}}\) denote the dimer--monomer hopping pattern~\eqref{eq:strong-dimer} on \(P_{\mathrm{dim}}\) with values \(\{2, h\}\). Then \(w_{\mathrm{dim}}\) is two-valued and dispersive, and:
\begin{enumerate}
  \item For every torus repetition \(N : I \to \Nat\) with \(N_i \ge 3\), letting \(W_{\mathrm{dim}}\) be the periodic repetition of \(w_{\mathrm{dim}}\), \(m = 2p \prod_i N_i\), and \(V = 2q \prod_i N_i\), we have \(m q = V p\), \(0 < m < V\), \(W_{\mathrm{dim}}\) is two-valued with values \(\{2, h\}\), and for every \(\beta \ge 0\):
  \begin{equation}\label{eq:ins-all-G}
    \abs{G(W_{\mathrm{dim}}, m, U, \beta, 0; x, y)}
    \le \frac{512}{2^{\dist(\mathrm{cell}(x),\, \mathrm{cell}(y))}}
    \qquad \text{for all } x, y,
  \end{equation}
  while every eigenvalue \(\mu \in \C\) of the correlation matrix \(G(W_{\mathrm{dim}}, m, U, \beta, 0)\) satisfies the volume- and temperature-uniform bound \(\abs{\mu} \le 27648\,q\).
  \item For every aspect-ratio constant \(K \in \Nat\), there exists \(n_0 \in \Nat\) such that for every \(n \ge n_0\), every repetition vector \(N\) with \(n \le N_i \le K n\) for all \(i \in I\), every \(\beta > 0\), and every \(r, s \in [-1, 1]^I\),
  \begin{equation}\label{eq:ins-all-stiff}
    \abs{\Upsilon(W_{\mathrm{dim}}, m, U, \beta; r, s)} \le \left(\frac{3}{4}\right)^n.
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Canonical ground-state spectrum}\label{subsec:ins-ground}

The low-temperature orbital-basis expansion used for \(\beta \ge 10^9 q\) also controls the exact zero-temperature spectrum and the \(\beta \to \infty\) limit on every finite torus, independently of torus size. Two general zero-temperature theorems provide useful context: De Roeck and Salmhofer~\cite{drs2019} proved that a free-fermion spectral gap at the chemical potential persists under sufficiently weak short-range interactions, and Watanabe~\cite{watanabe2018} showed that for a finite-range \(U(1)\)-symmetric system with a unique uniformly gapped ground state, the ground-energy response to a boundary twist decays exponentially in the linear system size. In our fixed canonical sector, the orbital expansion supplies explicit finite-volume bounds on both the spectral gap and the curvature under independent layer twists, complementing the thermal bound~\eqref{eq:ins-all-stiff} that holds uniformly for all \(\beta > 0\).

\begin{theorem}[Gapped canonical ground state]\label{thm:ins-ground}
Under the hypotheses of Theorem~\ref{thm:all-temp}, for every repetition vector \(N\) with \(N_i \ge 3\), writing \(E(A, B)\) for the lowest eigenvalue of the Hermitian canonical Hamiltonian \(H(W_{\mathrm{dim}}, m, U, A, B)\):
\begin{enumerate}
  \item \emph{Unique gapped canonical ground state:} at zero field \(A = B = 0\), \(E(0, 0)\) is a simple eigenvalue separated from all other eigenvalues in sector \(\mathcal{S}_m\) by a spectral gap of at least \(1/2000\).
  \item \emph{Zero-temperature correlation decay:} for every \(x, y\), the zero-temperature limit \(G_\infty(x, y) = \lim_{\beta \to \infty} G(W_{\mathrm{dim}}, m, U, \beta, 0; x, y)\) exists and satisfies
  \begin{equation}\label{eq:ins-ground-G}
    \abs{G_\infty(x, y)} \le \frac{512}{4^{\dist(\mathrm{cell}(x),\, \mathrm{cell}(y))}}.
  \end{equation}
  \item \emph{Ground stiffness equals the zero-temperature limit:} for any \(n \in \Nat\) with \(n \le N_i\) for all \(i \in I\) and any \(r, s \in [-1, 1]^I\), the twisted ground energy \(f(t) = E(t A_{\mathrm{tw}}(r), t A_{\mathrm{tw}}(s))\) is twice differentiable at \(t = 0\), its normalized curvature \(\Upsilon_\infty(r, s) = f''(0) / V\) equals \(\lim_{\beta \to \infty} \Upsilon(W_{\mathrm{dim}}, m, U, \beta; r, s)\), and
  \begin{equation}\label{eq:ins-ground-stiff}
    \abs{\Upsilon_\infty(r, s)} \le \frac{6 V^2}{4^n}.
  \end{equation}
\end{enumerate}
\end{theorem}

\subsection{Ground-state energies across charge sectors}\label{subsec:ins-sectors}

Comparing the canonical ground energy \(E(m, m)\) against the lowest eigenvalue \(E(n, r)\) of \(H_{n, r}\) across \emph{all} independent electron-number sectors \((n, V - r)\) (\(0 \le n, r \le V\)) establishes both an \(O(1)\) orbital penalty and, for \(h \le U / 10^{15}\), an explicit \(O(U)\) piecewise-linear energy cone and single-particle charge gap.

\begin{theorem}[Ground-state energies in different charge sectors]\label{thm:multi-sector}
Under the hypotheses of Theorem~\ref{thm:all-temp}, for every repetition vector \(N\) with \(N_i \ge 3\) and all \(0 \le n, r \le V\):
\begin{enumerate}
  \item \emph{Coarse orbital penalty:} with \(\lambda = \lambda_{p,q}\) from~\eqref{eq:midgap-mu},
  \begin{equation}\label{eq:coarse-penalty}
    E(n, r) \ge E(m, m) + \lambda\bigl((n - m) + (r - m)\bigr)
      + \frac{98}{100}\bigl(\abs{n - m} + \abs{r - m}\bigr).
  \end{equation}
  \item \emph{Piecewise-linear energy cone and single-particle charge gap:} if in addition \(h \le U / 10^{15}\), then letting \(D(n, r) = E(n, r) - E(m, m) - \half U (n - r)\),
  \begin{equation}\label{eq:energy-cone}
    D(n, r) \ge \frac{U}{32}\,\lambda (n + r - 2m)
      + \frac{U}{64}\abs{n + r - 2m}
      + \frac{3 U}{8}\abs{n - r}.
  \end{equation}
  In particular, every one-particle excitation \((n, r)\) of \((m, m)\) satisfies \(D(n, r) \ge \frac{23}{64} U\), and any pair of opposite-charge one-particle excitations \((n, r)\) and \((k, l)\) with \(n = r + 1\) and \(l = k + 1\) obeys the single-particle charge gap bound
  \begin{equation}\label{eq:ins-charge-gap}
    E(n, r) + E(k, l) - 2 E(m, m) \ge \frac{23}{32} U.
  \end{equation}
\end{enumerate}
\end{theorem}

As illustrated in Figure~\ref{fig:insulator}(a), the bound~\eqref{eq:energy-cone} implies that the chemically shifted energy \(D_\lambda(n, r) = D(n, r) - \frac{\lambda U}{32}(n + r - 2m)\) is bounded below by a strict V-shaped cone in both change in layer imbalance \(T = n + r - 2m\) (lower-bound slope \(U/64\), or \(U/32\) per neutral electron--hole pair when \(n = r\)) and net charge imbalance \(Q = n - r\) (lower-bound slope \(3U/8\)), certifying genuine ground-state incompressibility in both the neutral and charged channels.

\subsection{Comparison on identical tori}\label{subsec:ins-contrast}

To complete Theorem~\ref{thm:main}(2), recall from Section~\ref{subsec:ord-cell} that the ordered pattern \(w\) is constructed on the widened window \((\omega_0, \delta_0)\) of~\eqref{eq:widened-window} containing \(\eta_{p,q} = \abs{2p - q}/q\), with repulsion threshold \(\min(\Delta, 10^{-10})\) and weak-hopping threshold \(\min(u, h_\ast(q))\) (shrinking the weak-hopping threshold further to \(\min(u, h_\ast(q), U / 10^{15})\) simultaneously brings the same comparison tori into the single-particle charge-gap regime of Theorem~\ref{thm:multi-sector}(2), while Theorem~\ref{thm:ins-ground} already applies throughout \(0 < v \le \min(u, h_\ast(q))\)). For any integer \(l\) sufficiently large, consider the torus of side lengths \(S_i = 2 q l P_i\). Because \(2 q l\) is even and divisible by \(2 q\), the same physical torus \(\Lambda_S\) is simultaneously:
\begin{itemize}
  \item a \((2 q l)\)-fold periodic repetition of the ordered cell \(P\) (with volume \(V = P_0 (2 q l)^n\) divisible by \(q\), so \(m = V p / q\) is an integer with \(\abs{2m - V} / V = \eta_{p,q} \in [\delta_0, 1 - 2\omega_0]\)); and
  \item a periodic repetition of the \(2q\)-site dimer--monomer cell \(P_{\mathrm{dim}}\) with repetition counts \(N_a = l P_a\) and \(N_i = 2 q l P_i\) (\(i \ne a\)), which satisfy \(l \le N_i \le (2 q \max_j P_j)\, l\) (fixed aspect ratio \(K = 2 q \max_j P_j\)) and exact filling \(m = 2p \prod_i N_i\).
\end{itemize}
Furthermore, any two sites \(x, y \in \Lambda_S\) at physical graph distance \(\dist(x, y) \ge (k + 2) \sum_i P_{\mathrm{dim}, i} = (k + 2)(2q + n - 1)\) necessarily lie at dimer-cell distance at least \(k\), so~\eqref{eq:ins-all-G} and~\eqref{eq:ins-all-stiff} yield~\eqref{eq:main-ins-G} and~\eqref{eq:main-ins-stiff} on the exact same torus, couplings \((2, v, U)\), and canonical sector \((m, V - m)\) where \(W^{(2ql)}\) realizes all ordered conclusions of Theorem~\ref{thm:main}(1).

\section{Discussion}\label{sec:discussion}

The ten theorems established in this work clarify several foundational questions about excitonic condensation and attractive Hubbard pairing from a strictly microscopic lattice viewpoint.

\paragraph{Counterflow response in bilayer heterostructures.}
In the repulsive spinless bilayer representation, our models contain purely repulsive on-site interlayer interactions \(U > 0\) and equal-and-opposite intralayer hopping, with no interlayer tunneling to lock the relative phase externally. Throughout the window~\eqref{eq:temp-window}, Theorem~\ref{thm:main}(1) proves positive counterflow stiffness \(\Upsilon(r, -r) \ge j \sum_i r_i^2 > 0\) (\(r \ne 0\)) in both dimensions, accompanied in three dimensions by uniform excitonic ODLRO~\cite{yang1962} with a macroscopic correlation-matrix eigenvalue \(\ge \half c V\), and in two dimensions by two-sided algebraic correlation decay whose leading correlation-matrix eigenvalue grows at least as \(g V / [2 P_0^2 (1 + 2 l)^{10^{-8}}]\) while remaining \(o(V)\) by Theorem~\ref{thm:plane}. Meanwhile, Theorem~\ref{thm:canonical}(3) establishes universally that \(\Upsilon(r, r) \le \Upsilon(r, -r)\). This inequality compares two equilibrium free-energy curvatures without forcing the in-phase curvature to vanish or determining a DC transport resistance, a distinction directly relevant to interpreting excitonic coherence, Coulomb drag, and counterflow resistance across quantum Hall double quantum wells~\cite{kellogg2004,eisenstein2004,eisenstein2014}, double bilayer graphene~\cite{li2017,liu2017}, and transition-metal dichalcogenide heterostructures~\cite{wang2019,qi2025}.

\paragraph{Consequences for the attractive Hubbard model.}
Under the unitary particle--hole mapping of Section~\ref{subsec:model-duality}, Theorem~\ref{thm:main} translates directly into a finite-temperature theorem for the spin-balanced attractive spin-\(1/2\) Hubbard model at arbitrary non-half filling \(m/V \in [\omega, 1 - \omega]\) per spin species (total Hubbard electron density \(2m/V\)) with \(\abs{2m/V - 1} \ge \delta\), identifying the bilayer counterflow curvature with the Hubbard charge-twist stiffness. Whereas exact half filling on bipartite lattices exhibits an enlarged \(SU(2)_\eta\) pseudospin symmetry relating on-site pairing and staggered charge order~\cite{yang1989,yz1990} (and the strong-coupling thermal ODLRO results at that symmetric chemical potential~\cite{ms2026,goel2026} work in the grand-canonical trace over particle numbers), fixing \(N_\uparrow = N_\downarrow = m \ne V/2\) selects a nonzero pseudospin magnetization so that rotations between the two channels no longer preserve the sector. For the uniform two-dimensional attractive Hubbard model away from half filling, numerical studies have long supported a BKT superconducting phase~\cite{scalettar1989}, and He~\cite{he2026} recently used auxiliary-field quantum Monte Carlo to estimate the BKT transition from the finite-size scaling of the leading eigenvalue of a momentum-space pairing matrix (which includes pairs of arbitrary spatial extent, whereas our eigenvalue bounds govern the matrix of on-site pairs throughout a prescribed temperature window without locating a sharp transition). Together, our theorems complement zero-temperature spin-reflection-positivity results~\cite{lieb1989,shenqiu1993,shen1996,gky2026}, finite-temperature susceptibility upper bounds~\cite{kubokishi1990}, and half-filled strong-coupling thermal ODLRO bounds~\cite{ms2026,goel2026} by establishing finite-temperature 3D superconducting ODLRO, 2D algebraic pair order, and positive superfluid stiffness directly inside fixed non-half-filled canonical sectors.

\paragraph{Role of local bond connectivity.}
Perhaps the sharpest conceptual lesson of Theorem~\ref{thm:main}(2) is that fixing the lattice geometry (square or simple cubic nearest-neighbor graph), the set of two hopping magnitudes \(\{2, v\}\), the uniform repulsion \(U > 0\), the rational filling \(p/q\), and even requiring all single-particle bands in both layers to be dispersive (Theorem~\ref{thm:dispersive}) does \emph{not} determine the finite-temperature phase. Placing the strong bonds on sublattice-imbalanced bipartite trees surrounded by an isolated-site reservoir generates large finite pseudospin multiplets coupled by second-order superexchange \(O(v^2 / U)\), yielding finite-temperature excitonic order and positive counterflow stiffness. Reassigning the same two hopping magnitudes to form disjoint strong dimers plus monomers (with different strong-bond multiplicity in general) opens an orbital gap that produces a dimerized insulator without excitonic order, with exponentially decaying exciton correlations at all temperatures, exponentially small twist curvatures at every positive temperature for bounded aspect ratios (Theorem~\ref{thm:all-temp}), and a unique gapped canonical ground state with ground-state incompressibility in both neutral and charged channels (Theorems~\ref{thm:ins-ground}--\ref{thm:multi-sector}). Experimentally, Zeng et al.~\cite{zeng2026} recently observed a superfluid-to-insulator transition of layer-imbalanced bilayer magnetoexcitons upon varying carrier density; our comparison holds the canonical particle numbers fixed while changing the strong-bond pattern, establishing both phases on identical tori without analyzing an interpolating transition between them.

\paragraph{Open problems.}
Several natural challenges remain open beyond the scope of Theorem~\ref{thm:main}:
\begin{enumerate}
  \item \emph{Uniform nearest-neighbor hopping.} Can one prove positive counterflow (superfluid) stiffness together with three-dimensional ODLRO or two-dimensional algebraic order at positive temperature in fixed non-half-filled sectors when all nearest-neighbor hopping amplitudes are equal (\(v = 2\), unit cell \(P_0 = 1\))? Both the half-filled strong-coupling grand-canonical results~\cite{ms2026,goel2026} and classical or quantum infrared bounds~\cite{fss1976,dls1978} leave this joint question open.
  \item \emph{Low-temperature limit.} Extending Theorem~\ref{thm:main}(1) from an arbitrary prescribed finite ratio \([b, B b]\) of scaled inverse temperatures to the entire low-temperature regime \(\beta v^2 / U \ge b\) for a single fixed hopping pattern (including its zero-temperature ground state) remains open.
  \item \emph{Two-dimensional critical behavior.} Park and Wu~\cite{pw2026} recently obtained sharp power-law asymptotics for the two-point function of the classical two-dimensional Villain model at sufficiently low temperature, but the canonical number projection and polymer corrections in Section~\ref{subsec:ord-exchange} prevent a direct application to our fermionic bilayer. Matching the upper and lower correlation exponents, locating a sharp BKT transition temperature \(T_{\mathrm{BKT}}\), and establishing the universal Nelson--Kosterlitz stiffness jump~\cite{nelsonkosterlitz1977} (accounting for the exciton-phase normalization in Section~\ref{subsec:model-ham}) remain open.
  \item \emph{Intermediate and strong repulsion in the insulating phase.} Theorems~\ref{thm:all-temp}--\ref{thm:multi-sector} treat the dimer--monomer insulator for \(0 < U \le 10^{-10}\); determining how far this rational-filling insulating phase persists once the repulsion becomes comparable to the dimer bonding energy is an interesting problem for future work.
\end{enumerate}

\appendix
\section{Formal Verification}\label{app:verification}

\subsection{Theorem concordance}\label{subsec:app-lean}

Every theorem and proof construction in Sections~\ref{sec:intro}--\ref{sec:insulator} corresponds directly to formally verified declarations in Lean~4.36.0 using Mathlib~\cite{lean4,mathlib}, packaged in the standalone Apache-2.0 repository \url{https://github.com/takkyu2/exciton-bilayer-lean} (commit \code{f40a78e}; archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25769013}). The repository contains \(2{,}320\) Lean \code{module} files totaling \(182{,}608\) physical lines: an independent specification \code{Challenge.lean} (\(509\) lines, \(23{,}857\) bytes, importing only pinned Mathlib and containing one intentional \code{sorry} placeholder for each of the ten public theorems), a public proof entry point \code{Solution.lean} (\(38\) lines, never importing \code{Challenge.lean}), \(2{,}316\) domain modules under \code{Exciton/} (all reachable from \code{Solution.lean}, with zero unused proof modules), the axiom checker \code{Axioms.lean} (\(14\) lines), and the independent preflight interface auditor \code{scripts/Interface.lean} (\(158\) lines). All \(2{,}317\) modules in the import closure of \code{Solution.lean} (\(181{,}927\) physical lines) contain zero \code{sorry} placeholders, zero \code{native_decide} calls, zero custom axioms, and zero compiler warnings. Table~\ref{tab:concordance} maps every theorem and proof stage in this paper to the corresponding Lean declarations and module families.

\begin{table}[!htbp]
\centering
\caption{Concordance between results in this paper and the standalone Lean~4.36.0 formalization \code{exciton-bilayer-lean}. All ten targets in \code{comparator.json} are stated in \code{Challenge.lean} and proved in \code{Solution.lean}.}
\label{tab:concordance}
\scriptsize
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}@{}}
\toprule
Paper result / section & Target in \code{Challenge.lean} & Primary proof modules (\code{Exciton/}) \\
\midrule
Theorem~\ref{thm:main} (unified 2D/3D ordered phases \& contrast) & \code{Exciton.bilayer_phases} (\code{BilayerPhases}) & \code{BeaconModel.lean}, \code{BeaconWindow.lean}, \code{BeaconMatch.lean}, \code{BeaconLaws.lean}, \code{BeaconScale.lean}, \code{BeaconSeed.lean}, \code{BeaconUpper.lean}, \code{BeaconPeak.lean}, \code{BeaconSum.lean} \\
Section~\ref{subsec:model-ham}--\ref{subsec:model-duality} (model, CAR, Hubbard duality) & \code{Fock}, \code{Sector}, \code{full}, \code{H}, \code{Z}, \code{G}, \code{stiffness} & \code{Model.lean}, \code{CAR.lean}, \code{Sector.lean}, \code{Duality.lean}, \code{MirrorResponse.lean} \\
Theorem~\ref{thm:canonical} (positivity \& twist comparison) & \code{Exciton.canonical_response} (\code{CanonicalResponse}) & \code{Positivity.lean}, \code{PublicBounds.lean} \\
Theorem~\ref{thm:plane} (2D upper bound \& \(o(V)\) modes) & \code{Exciton.plane_bounds} (\code{PlaneBounds}) & \code{Gauge.lean}, \code{Plane.lean}, \code{Radial.lean}, \code{Power.lean}, \code{Chart.lean}, \code{Occupation.lean}, \code{Planar.lean}, \code{PublicBounds.lean} \\
Theorem~\ref{thm:local-lb} (fixed-distance lower bound) & \code{Exciton.fixed_distance} (\code{LocalFloor}) & \code{MoveEnd.lean}, \code{DistanceFloor.lean}, \code{PublicBounds.lean} \\
Theorem~\ref{thm:dispersive} (absence of flat bands) & \code{Exciton.no_flat_bands} (\code{TwoBandSigns}) & \code{Bloch.lean}, \code{Pattern.lean}, \code{PublicBounds.lean} \\
Theorem~\ref{thm:multiplet} (bipartite ground multiplet) & \code{Exciton.ground_multiplet} (\code{GroundMultiplet}) & \code{SpinRange.lean}, \code{Subspace.lean}, \code{PublicMagnet.lean} \\
Theorem~\ref{thm:interior-charge} (uniform interior charge gap) & \code{Exciton.interior_charge} (\code{InteriorChargeGap}) & \code{ChargeFamily.lean}, \code{PublicMagnet.lean} \\
Section~\ref{sec:ordered} (two-tree cell, superexchange, vortices, 3D/2D order, stiffness) & \code{OrderedBox}, \code{PlanarBox}, \code{StiffBox}, \code{ModeBox}, \code{PhaseWindow} & \code{GridFrame.lean}, \code{GridPack.lean}, \code{GridForest.lean}, \code{GridDuo.lean}, \code{FanSize.lean}, \code{TreeCharge.lean}, \code{TrayGeometry.lean}, \code{TrayModel.lean}, \code{TideWindow.lean}, \code{CalmVolume.lean}, \code{VortChoose.lean}, \code{TwinRank.lean}, \code{DriftAll.lean}, \code{CubicScale.lean}, \code{JettyAverage.lean}, \code{JettyPower.lean}, \code{JettyAll.lean}, \code{MeltLocal.lean}, \code{MeltModel.lean} \\
Theorem~\ref{thm:all-temp} (all-\(T\) insulator) & \code{Exciton.all_temperatures} (\code{AllTemperatures}) & \code{Decay.lean}, \code{Insulator.lean}, \code{Occupation.lean}, \code{PublicPlateau.lean} \\
Theorem~\ref{thm:ins-ground} (\(T = 0\) ground state \& stiffness) & \code{Exciton.insulating_ground} (\code{InsulatingGround}) & \code{Padlock.lean}, \code{GroundResponse.lean}, \code{PublicPlateau.lean} \\
Theorem~\ref{thm:multi-sector} (multi-sector bounds \& gap) & \code{Exciton.plateau_energies} (\code{PlateauEnergies}) & \code{SingleCharge.lean}, \code{TwoSlopes.lean}, \code{PublicPlateau.lean} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Kernel verification}\label{subsec:app-verify}

On December~28, 2026 on an x86-64 Linux host, a single clean verification pass running \code{scripts/verify.sh} with \code{VERIFY_JOBS=4} (one thread per Lean worker) compiled all \(2{,}318\) buildable modules (\code{Challenge.lean}, \code{Solution.lean}, and all \(2{,}316\) \code{Exciton/} modules; longest dependency chain \(562\)) into an empty output directory with zero warnings in the solution closure, verified via \code{Axioms.lean} that all ten public theorems depend solely on \code{propext}, \code{Classical.choice}, and \code{Quot.sound}, and audited all \(21{,}771\) local solution kernel declarations (\(16{,}962\) theorems, \(4{,}039\) definitions, and \(17\) recursive plus \(2\) inductive implementation helpers verified disjoint from the logical closure) alongside all \(209\) challenge model declarations via \code{scripts/Interface.lean}. Fresh \code{leanexport} artifacts were then checked inside \code{bubblewrap} via \code{scripts/compare.sh} by both \code{con-ron --jobs=2 --verified} (accepting \(91{,}050\) exported declarations in \(27.03\)~s) and Lean~4.36.0's default kernel (\code{leanchecker}, \(207.25\)~s), terminating with \code{Your solution is okay!}. Standalone packaging left all \(2{,}320\) Lean source files \(100\%\) byte-for-byte identical (invariant \code{lean-sha256} in Table~\ref{tab:verify}), added English documentation, Palomar v0.4 metadata, and citation files, and passed offline manifest and contract verification via \code{python3 -B scripts/check.py --manifest}.

\begin{table}[!htbp]
\centering
\caption{Verification metrics and SHA-256 fingerprints recorded for the standalone repository \code{exciton-bilayer-lean}.}
\label{tab:verify}
\scriptsize
\renewcommand{\arraystretch}{1.02}
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}p{0.63\textwidth}@{}}
\toprule
Quantity & Recorded value \\
\midrule
Lean toolchain & \code{leanprover/lean4:v4.36.0} (\code{611c117bfaf7b7ae...}) \\
Mathlib pin & \code{v4.36.0} (\code{fc4f59e577feb1a4...}) \\
Standalone checkout size & \(2{,}343\) files, \(7{,}412{,}602\) bytes (\(7.07\) MiB; limit \(500\) MiB) \\
Zenodo archive (Concept / v1.0.0) & \url{https://doi.org/10.5281/zenodo.25769013} (\code{v1.0.0}: \code{10.5281/zenodo.25769014}) \\
Lean source inventory & \(2{,}320\) \code{module} files, \(182{,}608\) lines; \code{Challenge.lean} \(509\) lines / \(23{,}857\) B \\
Local declaration audit & \(21{,}771\) solution decls (\(16{,}962\) thms, \(4{,}039\) defs); \(209\) challenge decls \\
Dual-kernel Lake Comparator & \code{con-ron --jobs=2 --verified} (\(91{,}050\) decls, \(27.03\) s) + Lean default (\(207.25\) s), exit \(0\) \\
Total single-pass wall time & \(1{,}775.1\) s (build + audit \(1{,}465.3\) s); peak summed RSS \(15.28\) GiB, max child \(7.64\) GiB \\
Invariant \code{lean-sha256} (2,320 files) & {\tiny\code{df9ba9ddecb01d60f6806dabb3e5300d9ad92fe5cd0c6ad8fdae54028f65df9d}} \\
Standalone \code{inputs-sha256} (2,331 inputs) & {\tiny\code{e9e63d5bca870202d577ecca50ecab346b9e437898053d41d8a0e67493fd3386}} \\
Pre-packaging VM inputs SHA-256 & {\tiny\code{3a7b536395025e692376856b8eb70d628693f4c18f69e7a17bd8af007d080e08}} \\
Apache-2.0 \code{LICENSE} SHA-256 & {\tiny\code{cfc7749b96f63bd31c3c42b5c471bf756814053e847c10f3eb003417bc523d30}} \\
\bottomrule
\end{tabular}
\end{table}

\end{document}